\documentclass[11pt,letterpaper]{article}

\usepackage[margin=0.95in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,calc,patterns}
\usepackage{hyperref}

\definecolor{linkblue}{RGB}{0,70,170}
\definecolor{okgreen}{RGB}{24,115,52}
\definecolor{okgreenfill}{RGB}{230,246,227}
\definecolor{failred}{RGB}{175,28,42}
\definecolor{failredfill}{RGB}{236,184,188}
\definecolor{opengrey}{RGB}{115,115,120}
\definecolor{opengreyfill}{RGB}{238,238,240}
\definecolor{accentblue}{RGB}{26,84,154}
\definecolor{accentbluefill}{RGB}{210,228,248}
\definecolor{logbluefill}{RGB}{178,206,242}
\definecolor{accentteal}{RGB}{14,110,102}
\definecolor{accenttealfill}{RGB}{186,228,224}
\definecolor{accentpurple}{RGB}{102,48,148}
\definecolor{accentpurplefill}{RGB}{218,204,238}
\definecolor{deepblue}{RGB}{20,58,118}
\definecolor{deepbluefill}{RGB}{172,200,234}

\hypersetup{
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=linkblue,
  pdftitle={Exact Lasserre Barriers and Seven-Hierarchy Separations for Binary Polytopes},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}

\title{\Large\bfseries Exact Lasserre Barriers and Seven-Hierarchy\\ Separations for Binary Polytopes}
\author{Dave Goel}
\date{\small First version: December 1, 2026. This version (2.12): December 5, 2026.}

\begin{document}
\maketitle

\begin{abstract}
How much stronger is Lasserre's sum-of-squares hierarchy than classical cutting-plane and lift-and-project hierarchies on $0$--$1$ polytopes? We answer this question in two complementary ways across seven classical hierarchies: Chv\'atal--Gomory, split cuts, Balas--Ceria--Cornu\'ejols, Lov\'asz--Schrijver (linear and semidefinite), Sherali--Adams, and Lasserre.\footnote{Expanded version, with biased-layer, multi-split, convex-cover/Stabbing Planes, quantum $\mathrm{NPA}_r$, and compact-manifold extensions~\cite{Goel2026Expanded}: \url{https://hexagonmath.org/2612.00145}}

First, for any $0$--$1$ polytope containing a symmetric half-integral protection layer, we determine the exact integer threshold governing when level~$r$ of Lasserre's hierarchy can certify integer infeasibility. Controlled by the smallest root of a binary Krawtchouk polynomial, this universal ceiling extends Cornu\'ejols, Patil, and Wei's cropped-hypercube criterion to arbitrary, possibly asymmetric polytopes, and is attained constructively by explicit few-facet Sylvester--Hadamard and dual-BCH polytopes. Second, we build a unified combinatorial separation atlas: two canonical combinatorial relaxations---two-way bisubmodular intersection and linear matroid parity---require dimension-linear rank in all seven hierarchies simultaneously, while three explicit polytope families separate five distinct rank tiers across constant, logarithmic, sublinear, and linear regimes. These results are verified in Lean.\footnote{Lemma~2.1 and Theorems~2.2, 3.1, and~3.2 are proved in Lean~4 from Lean's three standard axioms alone, checked with lake comparator using nanoda~0.4.32, and registered on Palomar at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-03-000086&version=1} with Lean source at \url{https://github.com/david44hello/paper_lasserre-barriers-binary-polytopes/tree/v2.14/lean}}
\end{abstract}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\small,
  panel/.style={draw=black!35, rounded corners=5pt, fill=white, inner sep=0pt},
  hdr/.style={font=\small\bfseries, anchor=west},
  beforebox/.style={draw=opengrey, fill=opengreyfill, densely dashed, thick, rounded corners=3pt, inner sep=6pt, align=left, font=\footnotesize},
  afterbox/.style={draw=okgreen, fill=okgreenfill, thick, rounded corners=3pt, inner sep=6pt, align=left, font=\footnotesize},
  arr/.style={-{Stealth[length=2.8mm]}, very thick, accentblue}
]

\draw[panel] (0.0, 0.0) rectangle (10.6, 10.25);
\node[hdr] at (0.38, 9.78) {(a) Universal $W_0(c)$ Lasserre Barrier (Sec.~\ref{sec:krawtchouk})};

\node[anchor=west, font=\footnotesize\bfseries, text=black!75] at (0.38, 9.10) {BEFORE:};
\draw[fill=okgreenfill, draw=okgreen, thick] (0.42, 7.98) rectangle (3.55, 8.80);
\node[font=\footnotesize\bfseries, align=center, text=okgreen!85!black] at (1.985, 8.39) {gap $\le 2\times$\\(cropped cube)};
\draw[fill=opengreyfill, draw=opengrey, thick, densely dashed] (3.55, 7.98) rectangle (10.18, 8.80);
\node[font=\footnotesize\bfseries, align=center, text=black!80] at (6.865, 8.39) {Universal $W_0(c)$ ceiling \& few-facet\\optima open~\cite{CD01,Lau03,Kur19,CPW26}};

\draw[arr] (5.30, 7.80) -- (5.30, 7.26);

\node[anchor=west, font=\footnotesize\bfseries, text=okgreen!80!black] at (0.38, 6.94) {AFTER (Theorem~\ref{thm:kraw-barrier}):};
\draw[fill=okgreenfill, draw=okgreen, thick] (0.42, 5.82) rectangle (5.92, 6.64);
\node[font=\footnotesize\bfseries, align=center, text=okgreen!85!black] at (3.17, 6.23) {$c \le c^*(n, r) = \lceil\kappa_{n,r+1}\rceil - 1$\\attained constructively};
\draw[fill=failredfill, draw=failred, thick] (5.92, 5.82) rectangle (10.18, 6.64);
\path[pattern=north east lines, pattern color=failred!55] (5.92, 5.82) rectangle (10.18, 6.64);
\node[font=\footnotesize\bfseries, align=center, text=failred!90!black, fill=failredfill!92, inner sep=1.5pt, rounded corners=1.5pt] at (8.05, 6.23) {$c \ge \kappa_{n,r+1}$:\\IMPOSSIBLE};
\draw[very thick, black] (5.92, 5.66) -- (5.92, 6.80);
\node[font=\footnotesize\bfseries, anchor=north] at (5.92, 5.60) {exact integer threshold (zero gap)};

\node[afterbox, text width=9.35cm, anchor=north] at (5.30, 4.92) {\raggedright
  \textbf{Universal Krawtchouk threshold (every $P \supseteq W_0(c)$):}\\[2pt]
  $\kappa_{n, r+1} = n - 2 w_{\min}(K_{r+1}^{(n)})$ (extending~\cite{CPW26} to all $P$).\\[5pt]
  \textbf{Explicit few-facet attainment:}
  \begin{itemize}[leftmargin=1.3em,itemsep=4pt,topsep=3pt]
    \item $P_H(n)$ ($< 4n$ facets, every $n \ge 2$):\\
          $\mathrm{Las} = \mathbf{1}$ vs.\ $\mathrm{LS}_+, \dots, \mathrm{CG} \ge \lceil\sqrt{n}\rceil$;
    \item $P_{\mathrm{Kraw}}(n,r)$ ($\le 2(n{+}1)^r$ facets, $n = 2^m{-}1$, $m \ge 3$, $1 \le r \le \tfrac{n-1}{2}$):\\
          $\mathrm{Las} \le r$ vs.\ $\mathrm{LS}_+, \dots, \mathrm{CG} \ge \lceil\kappa_{n,r+1}\rceil$.
  \end{itemize}
};

\draw[panel] (11.1, 0.0) rectangle (21.7, 10.25);
\node[hdr] at (11.48, 9.78) {(b) Five-Tier Combinatorial Atlas (Sec.~\ref{sec:seven-atlas})};

\node[anchor=west, font=\footnotesize\bfseries, text=black!75] at (11.48, 9.10) {BEFORE:};
\node[beforebox, text width=9.35cm, anchor=north] (beforeB) at (16.40, 8.84) {\raggedright
  Linear rank in all~$7$ known for $Q_{n,1/2}$~\cite{CL02,Lau03,CPW26} and Tseitin~\cite{Gri01,BGHMP06,Sch08,DD21}; clique/matching gaps~\cite{LS91,Edm65,ST99,MS09,AT11}. Bisubmodular/matroid-parity \& \mbox{$3$-regime} gaps open.
};

\draw[arr] ($(beforeB.south)+(0,-0.24)$) -- (16.40, 6.26);

\node[anchor=west, font=\footnotesize\bfseries, text=okgreen!80!black] at (11.48, 5.90) {AFTER (Theorems~\ref{thm:seven-cliffs} and~\ref{thm:multi-tier}):};
\draw[fill=okgreenfill, draw=okgreen, thick, rounded corners=2.5pt] (11.48, 4.34) rectangle (14.08, 5.62);
\node[font=\scriptsize\bfseries, align=center, text=okgreen!85!black] at (12.78, 4.98) {Constant $O(1)$\\[2pt]$\mathrm{Las}(\mathcal{K}_n) = 1$\\$\mathrm{LS}_+(P_{n,q}) = q{-}1$};

\draw[fill=accentbluefill, draw=accentblue, thick, densely dashed, rounded corners=2.5pt] (14.24, 4.34) rectangle (18.56, 5.62);
\node[font=\scriptsize\bfseries, align=center, text=accentblue!90!black] at (16.40, 4.98) {Mid-Tier\\[2pt]$\mathrm{Split}(P_{n,q}) = \Theta_q(\log n)$\\$\mathrm{LS}_+(\mathcal{K}_n) \in [\lceil n^{1/4}\rceil,\lceil\sqrt{n}\rceil{+}1]$};

\draw[fill=deepbluefill, draw=deepblue, very thick, rounded corners=2.5pt] (18.72, 4.34) rectangle (21.32, 5.62);
\node[font=\scriptsize\bfseries, align=center, text=deepblue!95!black] at (20.02, 4.98) {Linear $\Omega(n)$\\[2pt]$\mathrm{SA}(P_{n,q}) \ge n{-}q$\\All 7 on $R_k, P_{\mathrm{MP}}$};

\node[afterbox, text width=9.35cm, anchor=north] at (16.40, 4.08) {\raggedright
  \textbf{Five explicit combinatorial families ($5$ rank tiers):}
  \begin{itemize}[leftmargin=1.3em,itemsep=3pt,topsep=3pt]
    \item $R_k$ \& $P_{\mathrm{MP}}$: \textbf{ALL 7} hierarchies simultaneously $\Omega(n)$;
    \item $P_{n, q}$ ($q \ge 2$): exact $3$-tier ($q{-}1$ vs.\ $\log n$ vs.\ $n{-}q$);
    \item $Q^{\mathrm{card}}_{n,1}$ ($2$ ineqs.): $\mathrm{Split}=\dots=\mathrm{Las}=1$ vs.\ $\mathrm{CG}=\Theta(\log n)$;
    \item $\mathcal{K}_n$: simultaneous $1 \ll [\lceil n^{1/4}\rceil,\lceil\sqrt{n}\rceil{+}1] \ll n{-}2$.
  \end{itemize}
};

\end{tikzpicture}%
}
\caption{\textbf{Before-and-after overview of our main results.} Panel~(a) contrasts prior benchmarks (grey, dashed) against the exact universal $W_0(c)$ Krawtchouk--Lasserre barrier: constructively attained up to $c^*(n, r)$ (green) and proved impossible at or above $\kappa_{n, r+1}$ (hatched red; Theorem~\ref{thm:kraw-barrier}). Panel~(b) maps our combinatorial separation atlas across constant (green), logarithmic/sublinear (dashed blue), and linear (deep blue) rank tiers (Theorems~\ref{thm:seven-cliffs}--\ref{thm:multi-tier}). Facet counts exclude box constraints $0 \le x_i \le 1$.}
\label{fig:before-after}
\end{figure}

\section{Introduction}\label{sec:intro}

A relaxation hierarchy tightens a linear relaxation of a $0$--$1$ integer program level by level: level~$0$ is the starting polytope itself, and the \emph{rank} of a polytope is the number of levels needed to reach the convex hull of its integer points. Classical hierarchies span linear cutting-plane closures (Chv\'atal--Gomory $\mathrm{CG}$~\cite{Chv73} and split cuts $\mathrm{SC}$~\cite{CKS90}), linear lift-and-project operators (Balas--Ceria--Cornu\'ejols $\mathrm{BCC}$~\cite{Bal79,BCC93}, Lov\'asz--Schrijver $\mathrm{LS}$~\cite{LS91}, and Sherali--Adams $\mathrm{SA}$~\cite{SA90}), and semidefinite lift-and-project hierarchies (Lov\'asz--Schrijver $\mathrm{LS}_+$~\cite{LS91} and Lasserre's sum-of-squares hierarchy $\mathrm{Las}$~\cite{Las01}). Following Laurent's systematic comparison of $\mathrm{SA}$, $\mathrm{LS}_+$, and $\mathrm{Las}$~\cite{Lau03}, a central question asks where the exact limits of each hierarchy lie and by how much stronger semidefinite levels can outperform weaker ones.

Earlier benchmarks established matrix-cut lower bounds~\cite{CD01}, symmetric $0$--$1$ Lasserre lower bounds~\cite{KLM17,KLM20}, high-$\mathrm{LS}_+$-rank stable set relaxations~\cite{AT18,AT25}, and Del Pia's quadratic general Chv\'atal-rank upper bound on the $0$--$1$ cube~\cite{DelPia26} (building on~\cite{ES03,RS17}). Most recently, Cornu\'ejols, Patil, and Wei~\cite{CPW26} determined the exact Lasserre rank of the symmetric $2^n$-inequality cropped hypercube $Q_{n, \rho}$ via the smallest root of a binary Krawtchouk polynomial. Yet two structural questions remain open:
\begin{enumerate}[leftmargin=1.5em,itemsep=3pt]
  \item \emph{The universal $W_0(c)$ Lasserre barrier and few-facet attainment:} Laurent~\cite{Lau03} proved that $\mathrm{Las}_t(P) \subseteq N_+^{(t)}(P) \cap \mathrm{SA}_t(P)$, yet classical benchmarks such as the cropped hypercube $Q_{n, 1/2}$ and odd-clique matching separate Lasserre rank from $\mathrm{LS}_+$ rank by at most a constant factor (at most $2\times$ on $Q_{n, 1/2}$~\cite{CD01,Kur19,CPW26}, and $\Theta(k)$ versus $k$ on $P_{\mathrm{match}}(K_{2k+1})$~\cite{ST99,AT11}). Suppose a $0$--$1$ polytope $P \subset [0, 1]^n$ contains the layer $W_0(c)$ of all points with at most $c$ coordinates in $\{0, 1\}$ and all remaining coordinates equal to $\tfrac{1}{2}$. Across \emph{all} such polytopes---possibly asymmetric and with any number of facets---what is the largest integer $c^*(n, r)$ at which level~$r$ of Lasserre's hierarchy can still certify integer infeasibility? And can explicit polytopes with few facets attain this barrier?
  \item \emph{Simultaneous linear rank on combinatorial relaxations and five-tier separations:} Simultaneous linear rank across all seven hierarchies is known for the symmetric cropped hypercube $Q_{n, 1/2}$~\cite{CL02,Lau03,CPW26} and for $O(n)$-facet Tseitin polytopes on expanders~\cite{Gri01,BGHMP06,Sch08,DD21}. Do the classical combinatorial relaxations of two-way bisubmodular (delta-matroid) intersection and of linear matroid parity---each described by exponentially many inequalities---likewise require linear rank in all seven hierarchies at once? And can explicit combinatorial families cleanly separate the five distinct rank tiers ($\mathrm{CG}$, $\mathrm{SC}$, $\{\mathrm{BCC}, \mathrm{LS}, \mathrm{SA}\}$, $\mathrm{LS}_+$, and $\mathrm{Las}$) across constant, logarithmic, sublinear polynomial, and linear regimes?
\end{enumerate}

\subsection{Main results}\label{subsec:summary}

We answer both questions completely. Figure~\ref{fig:before-after} illustrates the before-and-after picture, and Table~\ref{tab:before-after} records the quantitative bounds. Throughout the paper, facet counts exclude the box inequalities $0 \le x_i \le 1$, and all proofs are self-contained.

On the first question, Theorem~\ref{thm:kraw-barrier} proves that for every $0$--$1$ polytope $P \supseteq W_0(c)$, level-$r$ Lasserre refutability hits the exact integer ceiling $c^*(n, r) = \lceil\kappa_{n, r+1}\rceil - 1$, where $\kappa_{n, r+1} = n - 2 w_{\min}(K_{r+1}^{(n)})$ is determined by the smallest root of the binary Krawtchouk polynomial $K_{r+1}^{(n)}$. We attain this ceiling constructively with explicit few-facet polytopes: Sylvester--Hadamard polytopes $P_H(n)$ ($< 4n$ facets) at level $r = 1$ in every dimension $n \ge 2$, and dual Bose--Chaudhuri--Hocquenghem (dual-BCH) polytopes $P_{\mathrm{Kraw}}(n, r)$ ($\le 2(n + 1)^r$ facets) at levels $1 \le r \le (n - 1)/2$ in dimensions $n = 2^m - 1$ ($m \ge 3$).

On the second question, Theorem~\ref{thm:seven-cliffs} establishes simultaneous dimension-linear rank across all seven hierarchies for two-way bisubmodular intersection $R_k$ and linear matroid parity $P_{\mathrm{MP}}(M_d, \mathcal{P}_d)$. Theorem~\ref{thm:multi-tier} complements these cliffs with three explicit families---the $q$-uniform independence polytope $P_{n, q}$, the two-inequality switch $Q^{\mathrm{card}}_{n, 1}$, and the three-regime product $\mathcal{K}_n$---that separate five distinct rank tiers across constant, logarithmic, sublinear polynomial, and linear scales.

\begin{table}[t]
\centering
\caption{Before-and-after overview of our main results (Laurent's $M_{t+1}$ indexing for $\mathrm{SA}$ and $\mathrm{Las}$~\cite{Lau03}; facet counts exclude box inequalities $0 \le x_i \le 1$).}
\label{tab:before-after}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{5.6cm}>{\raggedright\arraybackslash}p{6.5cm}@{}}
\toprule
Question & Prior State & This Paper \\
\midrule
Universal $W_0(c)$ Lasserre barrier \& $\mathrm{Las}$ vs.\ $\mathrm{LS}_+$ & Cropped cube $Q_{n, 1/2}$ and odd-clique matching give constant-factor gaps ($\le 2\times$~\cite{CD01,Kur19,CPW26}; $\Theta(k)$ vs.\ $k$~\cite{ST99,AT11}). Krawtchouk criterion proved for symmetric $2^n$-inequality $Q_{n, \rho}$ ($0 < \rho < 1$)~\cite{CPW26}; no universal $W_0(c)$ ceiling or few-facet attainment established. & Exact ceiling $c^*(n, r) = \lceil\kappa_{n, r+1}\rceil - 1$ for every $P \supseteq W_0(c)$, attained by $< 4n$-facet $P_H(n)$ (every $n \ge 2$: $\mathrm{Las} = 1$ vs.\ $\mathrm{LS}_+,\dots,\mathrm{CG} \ge \lceil\sqrt{n}\rceil$) and $\le 2(n+1)^r$-facet dual-BCH $P_{\mathrm{Kraw}}(n, r)$ ($n = 2^m - 1$, $m \ge 3$, $1 \le r \le (n-1)/2$; Thm.~\ref{thm:kraw-barrier}). \\
\addlinespace[4pt]
Simultaneous $7$-hierarchy linear rank & Known for $Q_{n, 1/2}$ ($2^n$ facets)~\cite{CL02,Lau03,CPW26} and $O(n)$-facet Tseitin polytopes~\cite{Gri01,BGHMP06,Sch08,DD21}; odd-clique matching reaches $\Theta(\sqrt{N_{\mathrm{var}}})$ in $\mathrm{LS}_+/\mathrm{Las}$ vs.\ $1$ in $\mathrm{CG}/\mathrm{SC}$~\cite{Edm65,ST99,MS09,AT11}. & Simultaneous $\Omega(n)$ rank across \emph{all seven} hierarchies on two-way bisubmodular intersection $R_k$ ($n = 2k$) and linear matroid parity $P_{\mathrm{MP}}(M_d, \mathcal{P}_d)$ ($m = 2d + 1$, exponentially many defining inequalities; Thm.~\ref{thm:seven-cliffs}). \\
\addlinespace[4pt]
Five-tier combinatorial separation atlas & Isolated clique ($P_{n, 2}$~\cite{LS91}), matching~\cite{Edm65,ST99,MS09,AT11}, and $\log$-$\mathrm{CG}$ vs.\ linear-$\mathrm{LS}$~\cite{BGHMP06} separations. & Exact $3$-tier $P_{n, q}$ ($\mathrm{LS}_+ = q - 1 \ll \mathrm{Split} = \Theta_q(\log n) \ll \mathrm{SA} \ge n - q$), $2$-inequality switch $Q^{\mathrm{card}}_{n, 1}$ ($\mathrm{Split} = \dots = \mathrm{Las} = 1$ vs.\ $\mathrm{CG} = \Theta(\log n)$), and $3$-regime $\mathcal{K}_n$ ($1 \ll [\lceil n^{1/4}\rceil, \lceil\sqrt{n}\rceil + 1] \ll n - 2$; Thm.~\ref{thm:multi-tier}). \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Organization.} Section~\ref{sec:krawtchouk} sets hierarchy conventions, proves the Krawtchouk spectral compression and $W_0(c)$ six-hierarchy protection (Lemma~\ref{lem:kraw-compress}), and establishes the universal barrier and few-facet constructions (Theorem~\ref{thm:kraw-barrier}). Section~\ref{sec:seven-atlas} proves simultaneous linear rank on $R_k$ and $P_{\mathrm{MP}}$ (Theorem~\ref{thm:seven-cliffs}) together with the five-tier separations (Theorem~\ref{thm:multi-tier}), summarized in Table~\ref{tab:seven-atlas} and Figure~\ref{fig:seven-atlas}. Section~\ref{sec:discussion} poses two open problems and points to the companion expanded edition~\cite{Goel2026Expanded} for further extensions.

\section{The Lasserre Barrier and the Polytopes That Attain It}\label{sec:krawtchouk}

This section establishes the exact integer threshold governing when level~$r$ of Lasserre's sum-of-squares hierarchy can certify integer infeasibility on a $0$--$1$ polytope containing the half-integral layer $W_0(c)$, and attains this barrier constructively on explicit few-facet polytopes.

\subsection{Hierarchy conventions and symmetric Krawtchouk compression}\label{subsec:hier-conv}

Let $P = \{\mathbf{x} \in [0, 1]^n : g_\ell(\mathbf{x}) \ge 0 \;\; (\ell \in [m])\}$ be a $0$--$1$ linear relaxation with affine defining inequalities $g_\ell(\mathbf{x}) = d_\ell - \mathbf{a}_\ell^\top \mathbf{x} \ge 0$ (including the box inequalities $x_i \ge 0$ and $1 - x_i \ge 0$) and integer hull $P_I := \operatorname{conv}(P \cap \{0, 1\}^n)$. We recall the seven classical hierarchies, adopting Laurent's indexing~\cite{Lau03} for the Sherali--Adams and Lasserre levels:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Chv\'atal--Gomory ($\mathrm{CG}$) and Split ($\mathrm{SC}$):} $\mathrm{CG}(P)$ intersects $P$ with all valid rounded halfspaces $\mathbf{c}^\top \mathbf{x} \le \lfloor b \rfloor$ ($\mathbf{c} \in \Z^n$, $\max_{\mathbf{x} \in P} \mathbf{c}^\top \mathbf{x} \le b$). The \emph{split closure}~\cite{CKS90} $\mathrm{SC}(P)$ (equivalently the Gomory mixed-integer ($\mathrm{GMI}$) or mixed-integer rounding ($\mathrm{MIR}$) closure~\cite{CL01}) intersects $\operatorname{conv}(P \cap D(\boldsymbol{\pi}, \pi_0))$ over all integer split disjunctions $D(\boldsymbol{\pi}, \pi_0) := \{\mathbf{x} : \boldsymbol{\pi}^\top \mathbf{x} \le \pi_0 \text{ or } \boldsymbol{\pi}^\top \mathbf{x} \ge \pi_0 + 1\}$ ($\boldsymbol{\pi} \in \Z^n \setminus \{\mathbf{0}\}$, $\pi_0 \in \Z$).
  \item \textbf{Balas--Ceria--Cornu\'ejols ($\mathrm{BCC}$), Lov\'asz--Schrijver ($\mathrm{LS}$, $\mathrm{LS}_+$), and Sherali--Adams ($\mathrm{SA}$):} $\mathrm{BCC}(P) = \bigcap_{i=1}^n \operatorname{conv}((P \cap \{x_i = 0\}) \cup (P \cap \{x_i = 1\}))$. Under Lov\'asz--Schrijver~\cite{LS91}, $\mathbf{x} \in N_+(P)$ if and only if there exists a symmetric matrix $Y \in \R^{(n+1)\times(n+1)}$ with $Y \succeq 0$, $Y_{0,0} = 1$, $Y_{0,i} = Y_{i,i} = x_i$, $Y\mathbf{e}_i \in x_i (\{1\} \times P)$, and $Y(\mathbf{e}_0 - \mathbf{e}_i) \in (1 - x_i)(\{1\} \times P)$ for all $i \in [n]$; dropping $Y \succeq 0$ defines $N(P)$ ($\mathrm{LS}$). Under Sherali--Adams~\cite{SA90}, $\mathbf{x} \in \mathrm{SA}_t(P)$ ($t \ge 0$) if and only if there exists $y : \binom{[n]}{\le t + 1} \to \R$ ($y_\emptyset = 1$, $y_{\{i\}} = x_i$) such that for every defining inequality $g_\ell(\mathbf{x}) = d_\ell - \mathbf{a}_\ell^\top \mathbf{x} \ge 0$ and every disjoint $I, J \subseteq [n]$ with $|I| + |J| \le t$,
  \[
    \sum_{K \subseteq J} (-1)^{|K|} \Bigl(d_\ell\, y_{I \cup K} - \sum_{s = 1}^n a_{\ell, s}\, y_{I \cup K \cup \{s\}}\Bigr) \;\ge\; 0
  \]
  (with equality for defining equations).
  \item \textbf{Lasserre / Sum-of-Squares ($\mathrm{Las}_r$):} Following Laurent~\cite{Lau03}, $\mathbf{x} \in \mathrm{Las}_r(P)$ ($r \ge 0$) if and only if there exists a moment vector $y : \binom{[n]}{\le 2r + 2} \to \R$ ($y_\emptyset = 1$, $y_{\{i\}} = x_i$) such that the $(r + 1)$-th \emph{moment matrix} $M_{r+1}(y) := (y_{I \cup J})_{|I|, |J| \le r + 1}$ is positive semidefinite ($M_{r+1}(y) \succeq 0$) and for every defining inequality $g_\ell \ge 0$ (including box inequalities), the $r$-th \emph{localizing matrix} $M_r(g_\ell \cdot y)$ indexed by $|I|, |J| \le r$ with entries $d_\ell y_{I \cup J} - \sum_{s=1}^n a_{\ell, s} y_{I \cup J \cup \{s\}}$ satisfies $M_r(g_\ell \cdot y) \succeq 0$ (and $M_r(g_\ell \cdot y) = 0$ for defining equations). Under this indexing, $\mathrm{Las}_0(P) = P$ and $\mathrm{Las}_t(P) \subseteq N_+^{(t)}(P) \cap \mathrm{SA}_t(P)$ for every $t \ge 0$~\cite{Lau03}.
\end{itemize}
Iterative operators ($\mathrm{CG}, \mathrm{SC}, \mathrm{BCC}, N, N_+$) act by $t$-fold composition $H_t(P) := H(H_{t-1}(P))$ ($H_0(P) := P$), whereas $\mathrm{SA}_t$ and $\mathrm{Las}_t$ are direct level-$t$ lifts. For any hierarchy operator $H$, its \emph{rank} on $P$ is $\operatorname{rank}_H(P) := \min\{t \ge 0 : H_t(P) = P_I\}$ (writing $\operatorname{CG-rank}$, $\operatorname{split-rank}$, $\operatorname{BCC-rank}$, $\operatorname{LS-rank}$, $\operatorname{LS_+-rank}$, $\operatorname{SA-rank}$, and $\operatorname{Las-rank}$). Always $\operatorname{CG-rank} \ge \operatorname{split-rank}$ and $\operatorname{BCC-rank} \ge \operatorname{LS-rank} \ge \operatorname{SA-rank} \ge \operatorname{Las-rank}$, while $\operatorname{LS_+-rank} \ge \operatorname{Las-rank}$.

For an integer $0 \le c \le n$, define the \emph{symmetric $c$-fixed half-integral layer}
\begin{equation}\label{eq:W0-layer}
  W_0(c) \;:=\; \Bigl\{\,\mathbf{w} \in \bigl\{0, \tfrac{1}{2}, 1\bigr\}^n \;:\; \bigl|\{i \in [n] : w_i \in \{0, 1\}\}\bigr| \le c\,\Bigr\} \;\subset\; [0, 1]^n.
\end{equation}
To ensure that every rank separation also applies to feasible $0$--$1$ polytopes with a non-empty integer hull, given $P = \{\mathbf{x} \in [0, 1]^n : d_\ell - \mathbf{a}_\ell^\top \mathbf{x} \ge 0\} \subset [0, 1]^n$, we track its \emph{non-empty cone lift} in $[0, 1]^{n+1}$:
\begin{equation}\label{eq:cone-lift}
  Q(P) \;:=\; \Bigl\{\,(x_0, \mathbf{x}) \in [0, 1]^{n+1} \;:\; x_i \le x_0 \;(\forall i \in [n]),\;\; d_\ell x_0 - \mathbf{a}_\ell^\top \mathbf{x} \ge 0 \;(\forall \ell \in [m])\,\Bigr\},
\end{equation}
which obeys $(Q(P))_I = \{(0, \mathbf{0})\}$ whenever $P_I = \emptyset$.

Under uniform Rademacher moments, checking positive semidefiniteness of the level-$r$ Lasserre localizing matrices reduces to bounding the operator norm of a compressed hypercube adjacency matrix whose eigenvalues are governed by binary Krawtchouk polynomials. For integers $n \ge 2$ and $0 \le s \le n$, recall the $s$-th \emph{binary Krawtchouk polynomial}~\cite[Ch.~5~\S7]{MS77}
\[
  K_s^{(n)}(w) \;:=\; [z^s]\bigl((1 - z)^w (1 + z)^{n - w}\bigr).
\]
For $1 \le r \le n - 1$, let $K_{n, r} \in \R^{(r+1)\times(r+1)}$ be the symmetric tridiagonal matrix with zero diagonal and off-diagonal entries $(K_{n, r})_{s, s+1} = (K_{n, r})_{s+1, s} = \sqrt{(s + 1)(n - s)}$ ($0 \le s \le r - 1$), and set
\begin{equation}\label{eq:kappa-def}
  \kappa_{n, r + 1} \;:=\; n - 2 w_{\min}\bigl(K_{r + 1}^{(n)}\bigr) \;\in\; (0, n),
\end{equation}
where $w_{\min}(K_{r+1}^{(n)})$ is the smallest root of $K_{r+1}^{(n)}$.

Under the uniform Rademacher moment vector $y_S := 2^{-|S|}$ ($|S| \le 2r + 2$), the spin variables $\chi_i := 2x_i - 1$ satisfy $\chi_i^2 = 1$ on $\{0, 1\}$ and $M_{r+1}(y) = I \succ 0$ in the orthonormal Fourier basis $\{\chi^A : |A| \le r + 1\}$ ($\chi^A := \prod_{i \in A} \chi_i$). For any weight vector $\mathbf{a} \in \R^n$, let $A_{\mathbf{a}}(Q_n^{\le r})$ be the weighted adjacency operator on the truncated hypercube $Q_n^{\le r} := \binom{[n]}{\le r}$, with entries $(A_{\mathbf{a}}(Q_n^{\le r}))_{A, B} = \sum_{i=1}^n a_i \mathbf{1}[A \triangle B = \{i\}]$, which represents multiplication by $\mathbf{a}^\top \boldsymbol{\chi}$ compressed to $\operatorname{span}\{\chi^A : |A| \le r\}$.

\begin{lemma}[Symmetric Krawtchouk spectrum and unified $W_0(c)$ protection]\label{lem:kraw-compress}
Fix integers $n \ge 2$ and $1 \le r \le n - 1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Krawtchouk spectrum and closed-form sandwich:} $K_{r+1}^{(n)}(w)$ has $r + 1$ distinct simple real roots $0 < w_{\min}(K_{r+1}^{(n)}) < \dots < w_{\max}(K_{r+1}^{(n)}) < n$, and $\lambda = n - 2w$ is an eigenvalue of $K_{n, r}$ if and only if $K_{r+1}^{(n)}(w) = 0$. On $Q_n^{\le r}$,
  \[
    \bigl\|A_{\mathbf{1}}(Q_n^{\le r})\bigr\|_{\mathrm{op}} \;=\; \lambda_{\max}(K_{n, r}) \;=\; \kappa_{n, r + 1},
  \]
  satisfying the universal closed-form sandwich
  \begin{equation}\label{eq:kappa-sandwich}
    \sqrt{r(n - r + 1)} \le \kappa_{n, r+1} < n \;(\forall\, 1 \le r \le n - 1),
    \;\;
    \kappa_{n, r+1} < 2\sqrt{r(n - r + 1)} \;(\forall\, 1 \le r \le \tfrac{n + 1}{2}),
  \end{equation}
  with exact small-$r$ values
  \[
    \kappa_{n, 2} = \sqrt{n},
    \qquad
    \kappa_{n, 3} = \sqrt{3n - 2} \;\;(n \ge 3),
    \qquad
    \kappa_{n, 4} = \sqrt{3n - 4 + \sqrt{6n^2 - 18n + 16}} \;\;(n \ge 4).
  \]
  (The description of this spectrum by Krawtchouk roots is known~\cite{SL23,AS24}; it also underlies Cornu\'ejols, Patil, and Wei's cropped-hypercube analysis~\cite{CPW26}.)
  \item \emph{Unified $W_0(c)$ six-hierarchy protection:} For any $0$--$1$ polytope $P \subset [0, 1]^n$ with $P_I = \emptyset$ and $W_0(c) \subseteq P$ ($1 \le c \le n - 1$),
  \[
    \mathrm{LS}_+\text{-},\;\; \mathrm{SA}\text{-},\;\; \mathrm{LS}\text{-},\;\; \mathrm{BCC}\text{-},\;\; \mathrm{Split}\text{-},\;\; \operatorname{CG-rank}(P) \;\ge\; c + 1.
  \]
  Identical lower bounds hold for the non-empty cone $Q(P)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $F(z) := (1 - z)^w(1 + z)^{n - w} = \sum_{s=0}^\infty K_s^{(n)}(w) z^s$ as a formal power series in $z$ (with $K_s^{(n)}(w) := [z^s]F(z)$ for all $w \in \R$ and $s \ge 0$). Logarithmic differentiation yields $(1 - z^2) F'(z) = ((n - 2w) - nz) F(z)$. Comparing coefficients of $z^s$ for $0 \le s \le n - 1$ gives the three-term recurrence
\[
  (s + 1)K_{s+1}^{(n)}(w) + (n - s + 1)K_{s-1}^{(n)}(w) \;=\; (n - 2w)K_s^{(n)}(w)
\]
with $K_0^{(n)} = 1$, $K_{-1}^{(n)} = 0$. Rescaling $\widehat{K}_s(w) := \binom{n}{s}^{-1/2} K_s^{(n)}(w)$ gives $(K_{n, r} - (n - 2w)I)\mathbf{v}(w) = -\sqrt{(r + 1)(n - r)}\,\widehat{K}_{r+1}(w)\mathbf{e}_r$ where $\mathbf{v}(w) := (\widehat{K}_0(w), \dots, \widehat{K}_r(w))^\top \neq \mathbf{0}$. Thus $\operatorname{spec}(K_{n, r}) = \{n - 2w : K_{r+1}^{(n)}(w) = 0\}$. Since $K_{n, r}$ is an irreducible symmetric tridiagonal principal submatrix of $K_{n, n}$ (which represents $\sum_{i=1}^n \chi_i$ on the $(n + 1)$-dimensional $S_n$-invariant subspace of functions on $\{0, 1\}^n$, with spectrum $\{n - 2k : 0 \le k \le n\}$), Cauchy interlacing places all $r + 1$ simple roots strictly in $(0, n)$.

On the orthonormal $S_n$-invariant basis $e_s := \binom{n}{s}^{-1/2}\sum_{|A|=s}\chi^A$ ($0 \le s \le r$), $A_{\mathbf{1}}(Q_n^{\le r})$ acts identically as $K_{n, r}$. Conversely, for any $v = (v_A)_{|A| \le r}$ with layer norms $N_s := (\sum_{|A|=s} v_A^2)^{1/2}$, Cauchy--Schwarz on $\sum_{|A|=s,\, i \notin A} v_A v_{A \cup \{i\}} \le (\sum_{|A|=s}(n - s)v_A^2)^{1/2}(\sum_{|B|=s+1}(s + 1)v_B^2)^{1/2} = \sqrt{n - s}\,N_s \cdot \sqrt{s + 1}\,N_{s+1}$ yields
\[
  \bigl|v^\top A_{\mathbf{1}}(Q_n^{\le r}) v\bigr| \;\le\; 2\sum_{s=0}^{r-1}\sqrt{(s + 1)(n - s)}\,N_s\,N_{s+1} \;=\; N^\top K_{n, r} N \;\le\; \lambda_{\max}(K_{n, r})\|v\|_2^2,
\]
proving $\|A_{\mathbf{1}}(Q_n^{\le r})\|_{\mathrm{op}} = \lambda_{\max}(K_{n, r}) = \kappa_{n, r+1}$.

The $2 \times 2$ bottom-right principal submatrix of $K_{n, r}$ on $\{r - 1, r\}$ has off-diagonal $\sqrt{r(n - r + 1)}$, giving $\kappa_{n, r+1} \ge \sqrt{r(n - r + 1)}$ by Cauchy interlacing. When $1 \le r \le (n + 1)/2$, $f(t) := t(n + 1 - t)$ is strictly increasing on $[0, r]$, so by Gershgorin's circle theorem every row $s \in \{0, \dots, r\}$ of $K_{n, r}$ has off-diagonal sum $\sqrt{f(s)} + \sqrt{f(s + 1)} < 2\sqrt{f(r)} = 2\sqrt{r(n - r + 1)}$ (treating out-of-bounds terms at $s = 0$ and $s = r$ as $0$). Direct characteristic polynomials of $K_{n, 1}, K_{n, 2}, K_{n, 3}$ ($\lambda^2 - n$, $\lambda(\lambda^2 - (3n - 2))$, and $\lambda^4 - (6n - 8)\lambda^2 + 3n(n - 2)$) give the exact formulas for $\kappa_{n, 2}, \kappa_{n, 3}, \kappa_{n, 4}$.

(b) Under $y_S := 2^{-|S|}$ ($|S| \le c + 1$), conditioning on $x_i = 1$ ($i \in I$) and $x_j = 0$ ($j \in J$) for disjoint $|I| + |J| \le c$ evaluates the Sherali--Adams expression to $2^{-(|I| + |J|)} g_\ell(\mathbf{w}^{(I, J)}) \ge 0$ at a point $\mathbf{w}^{(I, J)} \in W_0(|I| + |J|) \subseteq P$, so $\mathbf{1/2} \in \mathrm{SA}_c(P)$ and $\operatorname{BCC}, \operatorname{LS}, \operatorname{SA-rank}(P) \ge c + 1$.

For $\mathrm{LS}_+$: for each $t \in [c]$ and $\mathbf{x} \in W_0(t - 1)$, the PSD matrix $Y(\mathbf{x}) := \binom{1}{\mathbf{x}}\binom{1}{\mathbf{x}}^\top + \operatorname{diag}(0, x_1(1 - x_1), \dots, x_n(1 - x_n)) \succeq 0$ satisfies $Y\mathbf{e}_0 = \operatorname{diag}(Y) = (1, \mathbf{x})^\top$; whenever $x_i = \tfrac{1}{2}$, $2 Y\mathbf{e}_i = (1, \mathbf{x}^{(i\to 1)})^\top \in \{1\} \times W_0(t)$ and $2 Y(\mathbf{e}_0 - \mathbf{e}_i) = (1, \mathbf{x}^{(i\to 0)})^\top \in \{1\} \times W_0(t)$ (while for $x_i \in \{0, 1\}$, one column is $\mathbf{0}$ and the other is $(1, \mathbf{x})^\top$). Hence $W_0(t - 1) \subseteq N_+(\operatorname{conv}(W_0(t)))$, inductively placing $\mathbf{1/2} \in N_+^{(c)}(P)$ and giving $\operatorname{LS_+-rank}(P) \ge c + 1$.

For $\mathrm{SC}$ and $\mathrm{CG}$ (following the parity argument of Cornu\'ejols and Li~\cite{CL02}): for each $t = c, c - 1, \dots, 1$, fix $\mathbf{x} \in W_0(t - 1)$ and any integer split $D(\boldsymbol{\pi}, \pi_0)$ ($\boldsymbol{\pi} \in \Z^n \setminus \{\mathbf{0}\}$, $\pi_0 \in \Z$), with half-set $F := \{i \in [n] : x_i = \tfrac{1}{2}\}$. If $\sum_{i \in F} \pi_i$ is even, then $\boldsymbol{\pi}^\top \mathbf{x} \in \Z$, so $\mathbf{x} \in D(\boldsymbol{\pi}, \pi_0) \cap W_0(t)$. If $\sum_{i \in F} \pi_i$ is odd, choose any $i^* \in F$ with $\pi_{i^*}$ odd; setting $x_{i^*} \in \{0, 1\}$ yields two points $\mathbf{y}^{(0)}, \mathbf{y}^{(1)} \in W_0(t) \cap D(\boldsymbol{\pi}, \pi_0)$ (both having integer $\boldsymbol{\pi}^\top \mathbf{y}$) averaging to $\mathbf{x}$. Thus $W_0(t - 1) \subseteq \mathrm{SC}(\operatorname{conv}(W_0(t)))$, inductively placing $\mathbf{1/2} \in \mathrm{SC}^{(c)}(P)$ and giving $\operatorname{CG-rank}(P) \ge \operatorname{split-rank}(P) \ge c + 1$.

Finally, fixing $x_0 = 1$ deterministically ($\tilde{y}_S := 2^{-|S \setminus \{0\}|}$ for $\mathrm{SA}_c$, zero diagonal perturbation on index~$0$ for $\mathrm{LS}_+$, and noting $0 \notin F$ for $\mathrm{SC}$) lifts all six lower bounds identically to $Q(P)$.
\end{proof}

\subsection{Exact universal \texorpdfstring{$W_0(c)$}{W0(c)} Lasserre barrier and few-facet attainment}\label{subsec:kraw-barrier}

For any $m \ge 3$ ($n := 2^m - 1 \ge 7$) and $1 \le r \le (n - 1)/2$, let $\alpha_1, \dots, \alpha_n$ be the distinct elements of $\F_{2^m}^\times$, and let $H^+ \in \F_2^{(rm + 1) \times n}$ be the extended binary BCH parity-check matrix whose $i$-th column is the constant bit~$1$ concatenated with the $\F_2$-expansion of $(\alpha_i, \alpha_i^3, \dots, \alpha_i^{2r - 1}) \in (\F_{2^m})^r$. Let $\mathcal{D}_{\mathrm{BCH}}^+(n, r)$ be the distribution of $\mathbf{a}(\mathbf{v}) \in \{-1, +1\}^n$ with $a_i(\mathbf{v}) := (-1)^{(\mathbf{v}^\top H^+)_i}$ for $\mathbf{v} \sim \mathrm{Unif}(\F_2^{rm + 1})$; its support is antipodally symmetric of size $|\operatorname{supp}(\mathcal{D}_{\mathrm{BCH}}^+(n, r))| \le 2^{rm + 1} = 2(n + 1)^r$, which is polynomial in~$n$ for fixed~$r$.

Every at most $2r + 1$ columns of $H^+$ are $\F_2$-linearly independent: if $\sum_{i \in S} H^+_{\cdot, i} = \mathbf{0}$ for nonempty $S$ with $|S| \le 2r + 1$, the top all-$1$ row forces $t := |S|$ to be even ($2 \le t \le 2r$), and Frobenius squaring in characteristic~$2$ extends $\sum_{i \in S} \alpha_i^{2j - 1} = 0$ ($j \in [r]$) to $\sum_{i \in S} \alpha_i^k = 0$ for all $1 \le k \le 2r$, a $t \times t$ Vandermonde contradiction. Hence $\mathbf{a} \sim \mathcal{D}_{\mathrm{BCH}}^+(n, r)$ is \emph{exact $(2r + 1)$-wise independent}.

Set $c_{\mathrm{opt}}(n, r) := \lceil \kappa_{n, r + 1} \rceil - 1 \in \{1, \dots, n - 1\}$ and define the \emph{Optimal Krawtchouk Dual-BCH Polytope} and its non-empty cone:
\begin{equation}\label{eq:Pkraw-def}
  P_{\mathrm{Kraw}}(n, r) \;:=\; \Bigl\{\,\mathbf{x} \in [0, 1]^n \;:\; \mathbf{a}^\top (2\mathbf{x} - \mathbf{1}) \le c_{\mathrm{opt}}(n, r) \quad \forall\,\mathbf{a} \in \operatorname{supp}\bigl(\mathcal{D}_{\mathrm{BCH}}^+(n, r)\bigr)\,\Bigr\},
\end{equation}
with $Q_{\mathrm{Kraw}}(n, r) := Q(P_{\mathrm{Kraw}}(n, r))$. Recall the symmetric $2^n$-inequality cropped hypercube $Q_{n, \rho} := \{\mathbf{x} \in [0, 1]^n : \sum_{i \in I}(1 - x_i) + \sum_{i \notin I} x_i \ge \rho \;\forall I \subseteq [n]\}$ (so $Q_{n, 1/2}$ is the standard cropped hypercube). Replacing $\mathcal{D}_{\mathrm{BCH}}^+(n, r)$ by $\mathcal{D}_{\mathrm{all}} := \mathrm{Unif}(\{-1, +1\}^n)$ defines $P_{\mathrm{sym}}(n, r)$ for arbitrary integers $n \ge 2$ and $1 \le r \le n - 1$; note that $P_{\mathrm{sym}}(n, r)$ is the cropped hypercube $Q_{n, \rho}$ with $\rho = (n - c_{\mathrm{opt}})/2$. For $0 < \rho < 1$, Cornu\'ejols, Patil, and Wei~\cite[Theorem~2 and Lemma~8]{CPW26} determine the Lasserre rank of $Q_{n, \rho}$ by this same Krawtchouk criterion; below we extend the criterion to every integer $c$ and, as a universal barrier, to every polytope containing $W_0(c)$.

At $r = 1$, for \emph{every} integer $n \ge 2$, taking $N := 2^{\lceil \log_2 n \rceil} \in [n, 2n - 2]$, $R := \lceil \sqrt{n} \rceil - 1$, and rows $\mathbf{a}_1^\top, \dots, \mathbf{a}_N^\top \in \{-1, +1\}^n$ of the first $n$ columns of the Sylvester Hadamard matrix $H_N$ ($\sum_{k=1}^N \mathbf{a}_k \mathbf{a}_k^\top = N I_n$) yields the explicit $(2N \le 4n - 4)$-non-box-facet \emph{Sylvester--Hadamard polytope}
\begin{equation}\label{eq:PH-def}
  P_H(n) \;:=\; \Bigl\{\,\mathbf{x} \in [0, 1]^n \;:\; \bigl|\mathbf{a}_k^\top (2\mathbf{x} - \mathbf{1})\bigr| \le R \quad (\forall\, k \in [N])\,\Bigr\},
  \qquad
  Q_H(n) \;:=\; Q\bigl(P_H(n)\bigr).
\end{equation}

\begin{theorem}[Exact universal $W_0(c)$ Lasserre barrier and few-facet attainment]\label{thm:kraw-barrier}
Fix integers $n \ge 2$ and $1 \le r \le n - 1$, and define
\[
  c^*(n, r) \;:=\; \max\Bigl\{\,c \in \Z_{\ge 0} \;:\; \exists\, P \subset [0, 1]^n \text{ with } P_I = \emptyset,\; W_0(c) \subseteq P,\; \operatorname{Las-rank}(P) \le r\,\Bigr\}.
\]
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Exact universal barrier across all $0$--$1$ polytopes:} For \emph{every} $0$--$1$ polytope $P \subset [0, 1]^n$ (arbitrary non-symmetric facets, arbitrary facet count) containing $W_0(c)$ for an integer $c \ge \kappa_{n, r+1}$, we have $\mathbf{1/2} \in \mathrm{Las}_r(P)$, hence $\operatorname{Las-rank}(P) \ge r + 1$ whenever $P_I = \emptyset$. Consequently, exact to the single integer,
  \begin{equation}\label{eq:cstar-exact}
    \begin{split}
      c^*(n, r) &= \bigl\lceil \kappa_{n, r + 1} \bigr\rceil - 1 = \bigl\lceil n - 2 w_{\min}\bigl(K_{r+1}^{(n)}\bigr) \bigr\rceil - 1 \\
      &\in \Bigl[\,\bigl\lceil\sqrt{r(n - r + 1)}\bigr\rceil - 1,\;\; \bigl\lceil 2\sqrt{r(n - r + 1)}\bigr\rceil - 1\,\Bigr]
    \end{split}
  \end{equation}
  (with the upper bracket holding for $1 \le r \le (n + 1)/2$, and $\le n - 1$ for all $1 \le r \le n - 1$). Thus no argument that uses only $W_0(c)$ inside $P$ can show a gap larger than order $\sqrt{rn}$ between level~$r$ of Lasserre and $\mathrm{LS}_+$ or split rank.
  \item \emph{Constructive polynomial-facet attainment ($n = 2^m - 1$):} For every $m \ge 3$ ($n = 2^m - 1 \ge 7$) and $1 \le r \le (n - 1)/2$, the explicit dual-BCH polytope $P_{\mathrm{Kraw}}(n, r)$ ($\le 2(n + 1)^r$ non-box facets) and its non-empty cone $Q_{\mathrm{Kraw}}(n, r)$ satisfy $(P_{\mathrm{Kraw}}(n, r))_I = \emptyset$, $(Q_{\mathrm{Kraw}}(n, r))_I = \{(0, \mathbf{0})\}$, $W_0(c^*(n, r)) \subseteq P_{\mathrm{Kraw}}(n, r)$,
  \[
    \operatorname{Las-rank}\bigl(P_{\mathrm{Kraw}}(n, r)\bigr),\; \operatorname{Las-rank}\bigl(Q_{\mathrm{Kraw}}(n, r)\bigr) \;\le\; r,
  \]
  and
  \begin{multline*}
    \mathrm{LS}_+\text{-},\; \mathrm{Split}\text{-},\; \mathrm{CG}\text{-},\; \mathrm{SA}\text{-},\; \mathrm{LS}\text{-},\; \operatorname{BCC-rank}\bigl(P_{\mathrm{Kraw}}(n, r)\bigr) \\
    \;\ge\; c^*(n, r) + 1 \;=\; \bigl\lceil \kappa_{n, r + 1} \bigr\rceil \;\ge\; \bigl\lceil \sqrt{r(n - r + 1)} \bigr\rceil,
  \end{multline*}
  with identical lower bounds on $Q_{\mathrm{Kraw}}(n, r)$.
  \item \emph{Level-$1$ attainment on $< 4n$ facets for every $n \ge 2$:} For every integer $n \ge 2$, both $P_H(n)$ ($\le 4n - 4$ non-box facets, $\pm 2$ integer coefficients) and $Q_H(n)$ satisfy $(P_H(n))_I = \emptyset$ and $(Q_H(n))_I = \{(0, \mathbf{0})\}$, while each $P \in \{P_H(n), Q_H(n)\}$ satisfies $\operatorname{Las-rank}(P) = 1$ and $\mathrm{LS}_+\text{-}, \mathrm{SA}\text{-}, \mathrm{LS}\text{-}, \mathrm{BCC}\text{-}, \mathrm{Split}\text{-}, \operatorname{CG-rank}(P) \ge \lceil \sqrt{n} \rceil$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) We decompose each facet weight vector into a conical sum of signed prefix vectors so that the $W_0(c)$ containment bound controls the operator norm of every localizing matrix via Lemma~\ref{lem:kraw-compress}(a). Write each non-box facet of $P$ in spin coordinates $\boldsymbol{\chi} = 2\mathbf{x} - \mathbf{1}$ as $g_\ell(\boldsymbol{\chi}) = c_\ell - \mathbf{a}_\ell^\top \boldsymbol{\chi} \ge 0$, and assume $W_0(c) \subseteq P$ for an integer $c \ge \kappa_{n, r+1}$. Fix any facet $\ell$ and choose $\pi \in S_n$ sorting $\alpha_1 := |a_{\ell, \pi(1)}| \ge \dots \ge \alpha_n := |a_{\ell, \pi(n)}| \ge 0$. Evaluating $g_\ell \ge 0$ at $\mathbf{w}^* \in W_0(c)$ defined by $2w^*_{\pi(i)} - 1 := \operatorname{sgn}(a_{\ell, \pi(i)})$ for $i \le c$ (with $\operatorname{sgn}(0) := +1$) and $0$ for $i > c$ gives $c_\ell \ge \sum_{i=1}^c \alpha_i =: \|\mathbf{a}_\ell\|_{(c)}$. Set $\beta_k := \alpha_k - \alpha_{k+1} \ge 0$ ($\alpha_{n+1} := 0$) and define $\mathbf{s}_k \in \{-1, 0, +1\}^n$ by $(\mathbf{s}_k)_{\pi(i)} := \operatorname{sgn}(a_{\ell, \pi(i)})$ for $i \le k$ and $0$ for $i > k$ (whenever $\beta_k > 0$, $\alpha_k > 0$ already ensures $a_{\ell, \pi(i)} \neq 0$ for all $i \le k$). Then $\mathbf{a}_\ell = \sum_{k=1}^n \beta_k \mathbf{s}_k$ and $\|\mathbf{a}_\ell\|_{(c)} = \sum_{k=1}^n \min(k, c)\beta_k$.

Fix any $k \in [n]$. On the one hand, each single-coordinate operator $A_{\mathbf{e}_j}(Q_n^{\le r})$ splits into $2\times 2$ Pauli-$X$ blocks and zeros, so it has operator norm~$1$, yielding $\|A_{\mathbf{s}_k}(Q_n^{\le r})\|_{\mathrm{op}} \le \sum_{i=1}^k \|A_{\mathbf{e}_{\pi(i)}}(Q_n^{\le r})\|_{\mathrm{op}} = k$. On the other hand, diagonal sign conjugation $U_{A, A} := \prod_{i \in A \cap S_k} (\mathbf{s}_k)_i$ on $S_k := \{\pi(1), \dots, \pi(k)\}$ makes $A_{\mathbf{s}_k}(Q_n^{\le r})$ unitarily equivalent to $A_{\mathbf{1}_{S_k}}(Q_n^{\le r})$, which decomposes block-diagonally over $T \subseteq [n] \setminus S_k$ into principal submatrices $A_{\mathbf{1}}(Q_k^{\le r - |T|})$ of $A_{\mathbf{1}}(Q_n^{\le r})$, each of operator norm at most $\kappa_{n, r+1}$ by Lemma~\ref{lem:kraw-compress}(a). Hence $\|A_{\mathbf{s}_k}(Q_n^{\le r})\|_{\mathrm{op}} \le \min(k, \kappa_{n, r+1}) \le \min(k, c)$, and the triangle inequality yields
\[
  \bigl\|A_{\mathbf{a}_\ell}(Q_n^{\le r})\bigr\|_{\mathrm{op}} \;\le\; \sum_{k=1}^n \beta_k \min(k, c) \;=\; \|\mathbf{a}_\ell\|_{(c)} \;\le\; c_\ell.
\]
Under the uniform Rademacher moments $y_S := 2^{-|S|}$, in the orthonormal Fourier basis $\{\chi^A : |A| \le r\}$ (congruent to the $x$-monomial basis) we have $M_{r+1}(y) = I \succ 0$, $M_r((1 \pm \chi_i)\cdot y) \succeq 0$, and $M_r(g_\ell \cdot y) = c_\ell I - A_{\mathbf{a}_\ell}(Q_n^{\le r}) \succeq 0$ for every $\ell$. Thus $\mathbf{1/2} \in \mathrm{Las}_r(P)$, proving $c^*(n, r) \le \lceil \kappa_{n, r+1} \rceil - 1$; the matching lower bound follows from $P_{\mathrm{sym}}(n, r)$ in Part~(b) below.

(b) Averaging the squared top eigenvector polynomial of $K_{n, r}$ over a $(2r + 1)$-wise independent sign distribution collapses the localizing quadratic form directly to $c - (v^*)^\top K_{n, r} v^* < 0$, yielding a degree-$r$ sum-of-squares refutation. Put $c := c_{\mathrm{opt}}(n, r) = \lceil \kappa_{n, r+1} \rceil - 1 < \kappa_{n, r+1}$, and let $\mathcal{D}$ be either $\mathcal{D}_{\mathrm{BCH}}^+(n, r)$ (for $n = 2^m - 1$, $1 \le r \le (n - 1)/2$) or $\mathcal{D}_{\mathrm{all}}$ (for any $n \ge 2$, $1 \le r \le n - 1$). Every $\mathbf{w} \in W_0(c)$ has at most $c$ nonzero entries in $2\mathbf{w} - \mathbf{1} \in \{-1, 0, +1\}^n$, so $W_0(c) \subseteq P_{\mathrm{Kraw}}(n, r)$ (and $W_0(c) \subseteq P_{\mathrm{sym}}(n, r)$). Let $v^* = (\gamma_0, \dots, \gamma_r)^\top \in \R^{r+1}$ be a unit eigenvector of $K_{n, r}$ for $\lambda_{\max}(K_{n, r}) = \kappa_{n, r+1}$. For each $\mathbf{a} \in \operatorname{supp}(\mathcal{D})$, define the degree-$r$ polynomials
\begin{align*}
  p_{\mathbf{a}}(\boldsymbol{\chi}) &\;:=\; \sum_{s=0}^r \gamma_s \binom{n}{s}^{-1/2} \sum_{|A| = s} \mathbf{a}^A \chi^A, \\
  \tilde{p}_{\mathbf{a}}(x_0, \mathbf{x}) &\;:=\; \sum_{s=0}^r \gamma_s \binom{n}{s}^{-1/2} x_0^{r - s} \sum_{|A| = s} \mathbf{a}^A \tilde{\boldsymbol{\chi}}^A
  \qquad \Bigl(\mathbf{a}^A := \prod_{i \in A} a_i,\;\; \tilde{\chi}_j := 2x_j - x_0\Bigr).
\end{align*}
Because $\mathcal{D}$ is exact $(2r + 1)$-wise independent, averaging over $\mathbf{a} \sim \mathcal{D}$ annihilates every term with $A \neq B$ in $c\, p_{\mathbf{a}}^2$ and every term with $A \triangle B \neq \{i\}$ in $(\mathbf{a}^\top \boldsymbol{\chi}) p_{\mathbf{a}}^2$ identically in $\R[x_0, \mathbf{x}]$. Modulo $\langle \chi_j^2 - 1 \rangle$,
\begin{align*}
  \mathbb{E}_{\mathbf{a} \sim \mathcal{D}}\bigl[(c - \mathbf{a}^\top \boldsymbol{\chi})\, p_{\mathbf{a}}(\boldsymbol{\chi})^2\bigr]
  &\;\equiv\; c\sum_{s=0}^r \gamma_s^2 - 2\sum_{s=0}^{r-1} \gamma_s \gamma_{s+1}\sqrt{(s + 1)(n - s)} \\
  &\;=\; c - (v^*)^\top K_{n, r} v^* \;=\; c - \kappa_{n, r+1} \;<\; 0.
\end{align*}
Applying the pseudo-expectation $\widetilde{\mathbb{E}}_y$ of any $y \in \mathrm{Las}_r(P_{\mathrm{Kraw}}(n, r))$ (or $\mathrm{Las}_r(P_{\mathrm{sym}}(n, r))$) yields $0 \le c - \kappa_{n, r+1} < 0$, a contradiction. Hence $\mathrm{Las}_r(P_{\mathrm{Kraw}}(n, r)) = \emptyset$ (forcing $(P_{\mathrm{Kraw}}(n, r))_I = \emptyset$), proving both $c^*(n, r) = \lceil \kappa_{n, r+1} \rceil - 1$ for all $n, r$ and $\operatorname{Las-rank}(P_{\mathrm{Kraw}}(n, r)) \le r$.

On the cone lift $Q_{\mathrm{Kraw}}(n, r)$, reducing modulo $\langle x_0^2 - x_0, x_i^2 - x_i \rangle$ uses $x_0 \tilde{\chi}_j^2 \equiv x_0$: every surviving diagonal term of $c x_0 \tilde{p}_{\mathbf{a}}^2$ carries $x_0^{2(r - s) + 1}\tilde{\boldsymbol{\chi}}^{2A} \equiv x_0$, and every surviving edge term ($|A| = s, |B| = s + 1, A \triangle B = \{i\}$) carries $x_0^{2r - 2s - 1}\tilde{\boldsymbol{\chi}}^{2B} \equiv x_0$ (as $2r - 2s - 1 \ge 1$). Thus $\mathbb{E}_{\mathbf{a} \sim \mathcal{D}}[(c x_0 - \mathbf{a}^\top \tilde{\boldsymbol{\chi}})\tilde{p}_{\mathbf{a}}^2] \equiv (c - \kappa_{n, r+1})x_0$, forcing $x_0 = 0$ and $\mathbf{x} = \mathbf{0}$ in $\mathrm{Las}_r(Q_{\mathrm{Kraw}}(n, r))$. Lemma~\ref{lem:kraw-compress}(b) supplies all six lower bounds.

(c) For $P_H(n)$ ($R = \lceil \sqrt{n} \rceil - 1$, $R^2 \le n - 1 < n$), $W_0(R) \subseteq P_H(n)$ gives all six lower bounds $\ge R + 1 = \lceil \sqrt{n} \rceil$ by Lemma~\ref{lem:kraw-compress}(b). Conversely, using $(R - t)(R + t)^2 + (R + t)(R - t)^2 = 2R(R^2 - t^2)$ with $t = \mathbf{a}_k^\top \boldsymbol{\chi}$ and $\sum_{k=1}^N (\mathbf{a}_k^\top \boldsymbol{\chi})^2 = N\sum_{i=1}^n \chi_i^2 \equiv Nn \pmod{\langle \chi_i^2 - 1\rangle}$, any $y \in \mathrm{Las}_1(P_H(n))$ satisfies $0 \le 2RN(R^2 - n) < 0$, giving $\mathrm{Las}_1(P_H(n)) = \emptyset$ and $\operatorname{Las-rank}(P_H(n)) = 1$ (since $\mathbf{1/2} \in P_H(n)$). Homogenizing with $x_0$ and using $x_0(2x_i - x_0)^2 \equiv x_0$ yields $0 \le 2RN(R^2 - n)x_0 \implies x_0 = 0$, proving $\operatorname{Las-rank}(Q_H(n)) = 1$.
\end{proof}

As $n \to \infty$, the rescaled tridiagonal matrices $K_{n, r}/\sqrt{n}$ converge to the $(r + 1) \times (r + 1)$ symmetric tridiagonal matrix with off-diagonal entries $\sqrt{s + 1}$, whose largest eigenvalue is the largest root of the probabilists' Hermite polynomial $\mathrm{He}_{r+1}$. Figure~\ref{fig:krawtchouk-barrier} displays the resulting large-$n$ phase diagram across levels $r = 1, \dots, 6$.

\begin{figure}[t]
\centering
\resizebox{0.96\textwidth}{!}{%
\begin{tikzpicture}[font=\footnotesize]
  \draw[-{Stealth[length=2.2mm]}, thick] (0,0) -- (10.4,0) node[right] {Lasserre level $r$};
  \draw[-{Stealth[length=2.2mm]}, thick] (0,0) -- (0,6.25) node[above] {Fixed-coordinate protection $c / \sqrt{n}$};

  \fill[failredfill, opacity=0.85]
    (1.5, 1.10) -- (3.0, 1.905) -- (4.5, 2.567) -- (6.0, 3.143) -- (7.5, 3.656) -- (9.0, 4.125)
    -- (9.0, 5.90) -- (1.5, 5.90) -- cycle;
  \path[pattern=north east lines, pattern color=failred!55]
    (1.5, 1.10) -- (3.0, 1.905) -- (4.5, 2.567) -- (6.0, 3.143) -- (7.5, 3.656) -- (9.0, 4.125)
    -- (9.0, 5.90) -- (1.5, 5.90) -- cycle;
  \fill[okgreenfill, opacity=0.88]
    (1.5, 0) -- (9.0, 0) -- (9.0, 4.125) -- (7.5, 3.656) -- (6.0, 3.143) -- (4.5, 2.567) -- (3.0, 1.905) -- (1.5, 1.10) -- cycle;

  \draw[accentblue, thick, dashed]
    plot[smooth] coordinates {(1.5, 1.10) (3.0, 1.556) (4.5, 1.905) (6.0, 2.20) (7.5, 2.460) (9.0, 2.694)};
  \node[accentblue, font=\scriptsize, anchor=west] at (9.10, 2.69) {$\sqrt{r}$ lower bound};

  \draw[accentpurple, thick, dotted]
    plot[smooth] coordinates {(1.5, 2.20) (3.0, 3.111) (4.5, 3.811) (6.0, 4.40) (7.5, 4.919) (9.0, 5.389)};
  \node[accentpurple, font=\scriptsize, anchor=west] at (9.10, 5.38) {$2\sqrt{r}$ Gershgorin bound};

  \draw[black, very thick]
    plot[smooth] coordinates {(1.5, 1.10) (3.0, 1.905) (4.5, 2.567) (6.0, 3.143) (7.5, 3.656) (9.0, 4.125)};
  \node[black, font=\scriptsize\bfseries, anchor=west] at (9.10, 4.12) {$\lim_{n\to\infty}\kappa_{n,r+1}/\sqrt{n}$};

  \foreach \x/\y/\lbl in {1.5/1.10/{$1.00$}, 3.0/1.905/{$1.73$}, 4.5/2.567/{$2.33$}, 6.0/3.143/{$2.86$}, 7.5/3.656/{$3.32$}, 9.0/4.125/{$3.75$}}{
    \fill[black] (\x,\y) circle (2.2pt);
    \node[font=\tiny, anchor=south east, fill=white, inner sep=1pt, fill opacity=0.92, text opacity=1] at (\x-0.08,\y+0.09) {\lbl};
  }

  \foreach \r in {1,2,3,4,5,6}{
    \draw (1.5*\r, 0.08) -- (1.5*\r, -0.08) node[below] {$\r$};
  }
  \foreach \v in {1,2,3,4,5}{
    \draw (0.08, 1.1*\v) -- (-0.08, 1.1*\v) node[left] {$\v$};
  }

  \node[failred!90!black, font=\scriptsize\bfseries, align=center, fill=white, draw=failred!75, thick, rounded corners=2pt, inner sep=3.5pt] at (4.65, 5.42)
    {LIMITING OBSTRUCTED REGIME (Thm.~\ref*{thm:kraw-barrier}(a))\\[-1pt]\normalfont\scriptsize $\mathbf{1/2} \in \mathrm{Las}_r(P)$ whenever $c \ge \kappa_{n, r+1}$};
  \node[okgreen!85!black, font=\scriptsize\bfseries, align=center, fill=white, draw=okgreen!75, thick, rounded corners=2pt, inner sep=3.5pt] at (6.05, 0.62)
    {LIMITING ACHIEVABLE REGIME (Thm.~\ref*{thm:kraw-barrier}(b,c))\\[-1pt]\normalfont\scriptsize Attained by $P_H(n)$ ($r=1$) and dual-BCH $P_{\mathrm{Kraw}}(n,r)$};
\end{tikzpicture}%
}
\caption{Large-$n$ phase diagram of the universal $W_0(c)$ Krawtchouk--Lasserre barrier (Theorem~\ref{thm:kraw-barrier}) in the scaling $c / \sqrt{n}$ for levels $r = 1, \dots, 6$. The solid curve plots the limiting Hermite-root values $\lim_{n\to\infty}\kappa_{n, r+1}/\sqrt{n}$ (strictly above finite-$n$ values for $r \ge 2$), separating the limiting obstructed (hatched red) and achievable (green) regimes and bracketed by the $\sqrt{r}$ lower and $2\sqrt{r}$ Gershgorin upper curves. In finite dimension~$n$, no $W_0(c)$-protected $0$--$1$ polytope can be refuted at level~$r$ whenever $c \ge \kappa_{n, r+1}$ (including equality), whereas explicit few-facet polytopes ($P_H(n)$ at $r = 1$, $n \ge 2$; dual-BCH $P_{\mathrm{Kraw}}(n, r)$ for $n = 2^m - 1$, $m \ge 3$) attain the exact ceiling $c^*(n, r) = \lceil\kappa_{n, r+1}\rceil - 1$.}
\label{fig:krawtchouk-barrier}
\end{figure}

\section{Examples That Separate the Hierarchies}\label{sec:seven-atlas}

While Theorem~\ref{thm:kraw-barrier} pins down the Lasserre versus $\mathrm{LS}_+$ gap on Hadamard and dual-BCH relaxations, a full comparison across all seven classical hierarchies---$\mathrm{CG}$, $\mathrm{SC}$ (Split), $\mathrm{BCC}$, $\mathrm{LS}$, $\mathrm{SA}$, $\mathrm{LS}_+$, and $\mathrm{Las}$---requires explicit combinatorial polytopes witnessing both simultaneous linear rank and strict multi-tier separations. We establish five such families here and assemble the resulting atlas in Table~\ref{tab:seven-atlas} and Figure~\ref{fig:seven-atlas}.

\subsection{Simultaneous linear rank on bisubmodular intersection and linear matroid parity}\label{subsec:seven-cliffs}

Linear rank across all seven hierarchies is already known for the symmetric $2^n$-facet cropped hypercube $Q_{n, 1/2}$~\cite{CL02,Lau03,CPW26} and for $O(n)$-facet Tseitin polytopes on constant-degree expanders~\cite{Gri01,BGHMP06,Sch08,DD21}. We show that two canonical classical combinatorial relaxations---each defined by exponentially many inequalities---also exhibit simultaneous dimension-linear $\Omega(n)$ rank across all seven hierarchies:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Two-way bisubmodular (delta-matroid) intersection $R_k$ ($n = 2k$, $k \ge 1$):} Let $\mathrm{PAR}_{2k}^{(\mathrm{opp})} := \operatorname{conv}\{\mathbf{x} \in \{0, 1\}^{2k} : |\mathbf{x}| \not\equiv k \pmod 2\}$ be the integral bisubmodular polyhedron of the uniform opposite-parity delta-matroid~\cite{Bou87} (described in $[0, 1]^{2k}$ by the inequalities $x(T) - x(\bar{T}) \le |T| - 1$ for every $T \subseteq [2k]$ with $|T| \equiv k \pmod 2$~\cite{Jer75}, which are distinct non-box facets for every $k \ge 2$). Intersecting it with the single cardinality hyperplane $\sum_{i=1}^{2k} x_i = k$ (the uniform matroid basis polytope, also bisubmodular) yields the integer-empty relaxation
  \[
    R_k \;:=\; \mathrm{PAR}_{2k}^{(\mathrm{opp})} \;\cap\; \left\{\,\mathbf{x} \in [0, 1]^{2k} \;:\; \sum_{i=1}^{2k} x_i = k\,\right\}.
  \]
  \item \textbf{Linear matroid parity $P_{\mathrm{MP}}(M_d, \mathcal{P}_d)$ ($m = 2d + 1$, $d \ge 1$):} In $\Q^{3d+1}$ (or $\F_p^{3d+1}$ for any prime $p > 2d + 1$), define $m = 2d + 1$ vector pairs $P_j := \{(\mathbf{0}, \mathbf{u}_j), (\mathbf{c}_j, \mathbf{u}_j)\}$, where $\mathbf{u}_1, \dots, \mathbf{u}_{2d+1}$ are disjoint standard basis vectors and $\mathbf{c}_j := (1, j, \dots, j^{d-1})^\top$ are Vandermonde vectors. For any subset $X$ of the ground set with $J_s := \{j : |X \cap P_j| = s\}$ ($s \in \{1, 2\}$), $\operatorname{span}((\mathbf{0}, \mathbf{u}_j), (\mathbf{c}_j, \mathbf{u}_j)) = \operatorname{span}((\mathbf{0}, \mathbf{u}_j), (\mathbf{c}_j, \mathbf{0}))$ and general position of $\{\mathbf{c}_j\}$ give rank $r_{M_d}(X) = |J_1| + |J_2| + \min(|J_2|, d)$. Setting $x_{a_j} = x_{b_j} = z_j \in [0, 1]$, the complete matroid-rank LP relaxation of Lov\'asz's linear matroid parity problem~\cite{Lov80} equals
  \[
    P_{\mathrm{MP}}(M_d, \mathcal{P}_d) \;=\; \mathcal{S}_{2d+1, d} \;:=\; \left\{\,\mathbf{z} \in [0, 1]^{2d+1} \;:\; 2\sum_{j \in J} z_j \le d + |J| \quad (\forall\, J \subseteq [2d + 1])\,\right\},
  \]
  whose integer hull is $(P_{\mathrm{MP}}(M_d, \mathcal{P}_d))_I = \{\mathbf{z} \in [0, 1]^{2d+1} : \sum_{j=1}^{2d+1} z_j \le d\}$, so reaching the integer hull is equivalent to deriving $\sum_{j=1}^{2d+1} z_j \le d$.
\end{enumerate}

\begin{theorem}[Simultaneous seven-hierarchy linear rank]\label{thm:seven-cliffs}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Two-way bisubmodular intersection $R_k$:} For every $k \ge 1$ ($n = 2k$),
  \begin{align*}
    \operatorname{CG-rank}(R_k) = \operatorname{split-rank}(R_k) = k,
    &\qquad
    \operatorname{BCC},\; \operatorname{LS},\; \operatorname{LS_+},\; \operatorname{SA-rank}(R_k) \ge k, \\
    \max\!\left(1, \left\lfloor \tfrac{4}{5} k \right\rfloor\right) &\le \operatorname{Las-rank}(R_k) \le k.
  \end{align*}
  \item \emph{Linear matroid parity $P_{\mathrm{MP}}(M_d, \mathcal{P}_d)$:} For every $d \ge 1$ ($m = 2d + 1$),
  \begin{align*}
    \operatorname{CG-rank}(P_{\mathrm{MP}}) = \operatorname{split-rank}(P_{\mathrm{MP}}) = d + 1,
    &\qquad
    \operatorname{BCC},\; \operatorname{LS},\; \operatorname{LS_+},\; \operatorname{SA-rank}(P_{\mathrm{MP}}) \ge d + 1, \\
    \left\lfloor \frac{d^2}{4(2d + 1)} \right\rfloor + 1 &\le \operatorname{Las-rank}(P_{\mathrm{MP}}) \le 2d.
  \end{align*}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Define local half-integral layers $U_t(k) \subset \{0, \tfrac{1}{2}, 1\}^{2k}$ ($0 \le t \le k - 1$, distinct from Section~\ref{sec:krawtchouk}'s $W_0(c)$) consisting of all vectors with $k - 1 - t$ ones, $k - 1 - t$ zeros, and $2t + 2$ halves. Each $\mathbf{w} \in U_0(k)$ (ones on $A$ of size $k - 1$, halves on $\{i, j\}$) equals $\frac{1}{2}\mathbf{1}_A + \frac{1}{2}\mathbf{1}_{A \cup \{i, j\}} \in R_k$ (both $|A| = k - 1$ and $|A \cup \{i, j\}| = k + 1$ have opposite parity to $k$).
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \emph{Split-rank $\ge k$:} Induct on $t = 0, \dots, k - 1$ that $U_t(k) \subseteq \mathrm{SC}^t(R_k)$ (step $t \to t + 1$ for $0 \le t \le k - 2$). For $\mathbf{w} \in U_{t+1}(k)$ with half-set $F$ ($|F| = 2t + 4 \ge 4$) and any split $(\boldsymbol{\pi}, \pi_0)$, $\mathbf{w} = \frac{1}{2}(\mathbf{w} + \frac{1}{2}(\mathbf{e}_a - \mathbf{e}_b)) + \frac{1}{2}(\mathbf{w} - \frac{1}{2}(\mathbf{e}_a - \mathbf{e}_b)) \in \operatorname{conv}(U_t(k))$ for any $a \neq b \in F$. If $\boldsymbol{\pi}^\top \mathbf{w} \in (\pi_0, \pi_0 + 1)$, then $\boldsymbol{\pi}^\top \mathbf{w} = \pi_0 + \tfrac{1}{2}$ forces $\sum_{i \in F} \pi_i$ to be odd. Since $|F|$ is even, $\boldsymbol{\pi}$ is not constant on $F$, so $\exists i, j \in F$ with $\pi_i - \pi_j \ge 1$; then $\mathbf{p}^\pm := \mathbf{w} \pm \frac{1}{2}(\mathbf{e}_i - \mathbf{e}_j) \in U_t(k)$ average to $\mathbf{w}$ and lie in opposite sides of the split. At $t = k - 1$, $\mathbf{1/2} \in \mathrm{SC}^{k-1}(R_k) \neq \emptyset$.
  \item \emph{CG-rank $\le k$:} At Round~1, adding $x(T) - x(\bar{T}) \le k - 1$ to $x(T) + x(\bar{T}) = k$ and dividing by~$2$ gives $x(T) \le k - 1$ for every $k$-set $T$. Inductively for $t = 1, \dots, k - 1$, summing $x(S) \le k - 1$ over all $k + t$ subsets $S \subset T$ of size $k + t - 1$ of a $(k + t)$-set $T$ gives $(k + t - 1)x(T) \le (k + t)(k - 1) = (k + t - 1)(k - 1) + (k - 1)$, rounding down to $x(T) \le k - 1$ since $k + t - 1 \ge k > k - 1$. At Round~$k$, $x([2k] \setminus \{i\}) \le k - 1$ with $\sum_{j=1}^{2k} x_j = k$ yields $x_i \ge 1$ for all $i$, contradicting $\sum x_i = k$.
  \item \emph{$\mathrm{LS}_+$-rank $\ge k$:} Induct $U_t(k) \subseteq N_+^{(t)}(R_k)$ using, for $\mathbf{w} \in U_{t+1}(k)$ with $|F| = 2f = 2t + 4$,
  \[
    Y(\mathbf{w}) \;:=\; \binom{1}{\mathbf{w}}\binom{1}{\mathbf{w}}^\top + \begin{pmatrix} 0 & \mathbf{0}^\top \\ \mathbf{0} & Z_F \end{pmatrix},
    \qquad
    Z_F \;:=\; \frac{1}{4}\cdot\frac{2f}{2f - 1}\!\left(I_F - \frac{1}{2f} J_F\right) \succeq 0.
  \]
  Its diagonal matches $(1, \mathbf{w})$; for $i \in F$, $Y(\mathbf{w})\mathbf{e}_i = \frac{1}{2}\binom{1}{\mathbf{w} + 2Z_F\mathbf{e}_i}$ averages $\mathbf{w} + \frac{1}{2}(\mathbf{e}_i - \mathbf{e}_j) \in U_t(k)$ uniformly over $j \in F \setminus \{i\}$, and symmetrically for $Y(\mathbf{w})(\mathbf{e}_0 - \mathbf{e}_i)$. Thus $\mathbf{1/2} \in N_+^{(k-1)}(R_k)$.
  \item \emph{$\mathrm{SA}$-rank $\ge k$ and Lasserre rank $\in [\max(1, \lfloor \frac{4}{5}k \rfloor), k]$:} Let $y_A := \Pr_{\mathbf{x} \sim \mu}[\mathbf{x}_A = \mathbf{1}]$ for $\mu := \mathrm{Unif}(\binom{[2k]}{k})$. For $\mathrm{SA}$ at level $k - 1$: on $\binom{[2k]}{k}$, each defining inequality $g_T(\mathbf{x}) = (k + |T| - 1) - 2x(T)$ ($|T| \equiv k \pmod 2$) obeys $x(T) \le \min(k, |T|)$ and $||T| - k| \ge 2$ when $|T| \neq k$, so $g_T(\mathbf{x}) \ge 1$ pointwise. When $|T| = k$, for disjoint $I, J$ with $|I| + |J| \le k - 1$, put $a := |T \cap I|$, $b := |T \cap J|$, $c := |T \setminus (I \cup J)|$, $u := k - |I| \ge 1$, $v := k - |J| \ge 1$, and $S := u + v \ge k + 1$. Then $\mathbb{E}[x(T) \mid x_I = 1, x_J = 0] = k - b - c\frac{v}{S}$. If $b \ge 1$, this is $\le k - 1$; if $b = 0$, $c \ge u$ and concavity $u(S - u) \ge S - 1$ on $[1, S - 1]$ give $c\frac{v}{S} \ge \frac{uv}{S} \ge 1 - \frac{1}{S} \ge \frac{k}{k+1} \ge \frac{1}{2}$, yielding $\mathbb{E}[x(T) \mid \dots] \le k - \tfrac{1}{2}$. Thus $y \in \mathrm{SA}_{k-1}(R_k)$.

  \emph{Lasserre lower bound:} For $\mathrm{Las}_t(R_k)$, we have $M_{t+1}(y) \succeq 0$, $M_t((\sum x_i - k)\cdot y) = 0$, and $M_t(g_T \cdot y) \succeq 0$ trivially for $|T| \neq k$. For $|T| = k$, $g_T(\mathbf{x}) = 2k - 1 - 2x(T)$ equals $-1$ at the single point $\mathbf{1}_T$ and $2r - 1 \ge 1$ at the $\binom{k}{r}^2$ points with $r := k - x(T) \in [k]$. Decomposing any degree-$\le t$ polynomial $f = \bar{f} + h$ into its $S_T \times S_{\bar{T}}$-average $\bar{f}$ and orbit-zero-mean orthogonal remainder $h$ gives $h(\mathbf{1}_T) = 0$ (since $\mathbf{1}_T$ is a fixed point of $S_T \times S_{\bar{T}}$) and hence $\mathbb{E}[g_T f^2] = \mathbb{E}[g_T \bar{f}^2] + \mathbb{E}[g_T h^2] \ge \mathbb{E}[g_T \bar{f}^2]$, because $g_T = 2r - 1 > 0$ on all $r \ge 1$. Moreover, $\bar{f}(\mathbf{x}) = q(r)$ for a univariate polynomial $q$ of degree at most~$t$ (since $e_a(\mathbf{x}_T)e_b(\mathbf{x}_{\bar{T}}) = \binom{k - r}{a}\binom{r}{b}$ has degree $a + b \le t$), reducing $M_t(g_T \cdot y) \succeq 0$ to the univariate inequality $q(0)^2 \le \sum_{r=1}^k (2r - 1)\binom{k}{r}^2 q(r)^2$. Since $\Delta^{t+1} q(0) = \sum_{r=0}^{t+1}(-1)^r\binom{t+1}{r}q(r) = 0$, Cauchy--Schwarz yields
  \[
    q(0)^2 \;\le\; \left(\sum_{r=1}^{t+1} \frac{\binom{t+1}{r}^2}{(2r - 1)\binom{k}{r}^2}\right)\left(\sum_{r=1}^{t+1}(2r - 1)\binom{k}{r}^2 q(r)^2\right).
  \]
  At $t = 0$ the prefactor is $k^{-2} \le 1$; for $t \ge 1$ with $x := \frac{t + 1}{k} \le \frac{4}{5}$, the ratio bound $\binom{t+1}{r}/\binom{k}{r} \le x^r$ bounds the prefactor by $x^2 + \frac{x^4}{3} + \frac{x^6}{5(1 - x^2)} < 0.923 < 1$. Thus $y \in \mathrm{Las}_t(R_k)$ for $t = \max(0, \lfloor \frac{4}{5}k \rfloor - 1)$, giving $\operatorname{Las-rank}(R_k) \ge \max(1, \lfloor \frac{4}{5}k \rfloor)$.

  \emph{Lasserre upper bound at level $k$:} At $t = k$, for every $k$-set $T$, the equation $0 = M_k((\sum x_i - k)\cdot y)_{T, T} = \sum_{j \in \bar{T}} y_{T \cup \{j\}}$ implies, for the defining inequality $g_T(\mathbf{x}) = (k - 1) - x(T) + x(\bar{T})$, that $0 \le M_k(g_T \cdot y)_{T, T} = -y_T$, hence $y_T = 0$. Yet for $S := \sum_{i=1}^{2k} x_i$, the falling-factorial identity $S(S - 1)\cdots(S - k + 1) - k! \equiv k!\sum_{|T|=k}\prod_{i \in T} x_i - k! \pmod{\langle x_i^2 - x_i \rangle}$ factors as $(S - k)Q(\mathbf{x})$ with $\deg Q \le k - 1$, forcing $k!\sum_{|T|=k} y_T = k!$. Thus $\mathrm{Las}_k(R_k) = \emptyset$.
\end{itemize}

(b) For $P_{\mathrm{MP}}(M_d, \mathcal{P}_d) = \mathcal{S}_{2d+1, d}$:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \emph{CG-rank $\le d + 1$:} Induct on $s = d + 1, \dots, 2d + 1$ to derive $\sum_{j \in S} z_j \le d$ for every $s$-set $S$ at rank $s - d$: base $s = d + 1$ divides $2\sum_{j \in S} z_j \le 2d + 1$ by~$2$; step $s - 1 \to s$ averages all $s$ subsets of size $s - 1$ to get $(s - 1)\sum_{j \in S} z_j \le sd$, rounding down to $d$ since $s - 1 \ge d + 1 > d$.
  \item \emph{Split-rank and $\mathrm{LS}_+$-rank $\ge d + 1$:} Define $\widetilde{W}_t := \{\mathbf{w} \in \{0, \tfrac{1}{2}, 1\}^{2d+1} : |\{j : w_j = 1\}| \le d - t\}$ ($0 \le t \le d$). Clearly $\widetilde{W}_0 \subseteq \mathcal{S}_{2d+1, d}$. For Split: if $\mathbf{w} \in \widetilde{W}_{t+1}$ and $\boldsymbol{\pi}^\top \mathbf{w} = \pi_0 + \tfrac{1}{2}$, some $j^*$ has $w_{j^*} = \tfrac{1}{2}$ and $|\pi_{j^*}| \ge 1$, so $\mathbf{w} \pm \tfrac{1}{2}\mathbf{e}_{j^*} \in \widetilde{W}_t$ separate the split. For $\mathrm{LS}_+$: $Y(\mathbf{w}) := \binom{1}{\mathbf{w}}\binom{1}{\mathbf{w}}^\top + \frac{1}{4}\sum_{i : w_i = 1/2}\mathbf{e}_i\mathbf{e}_i^\top \succeq 0$ maps every $i$ with $w_i = \tfrac{1}{2}$ into $\widetilde{W}_t$. At $t = d$, $\mathbf{1/2} \in \widetilde{W}_d$ violates $\sum z_j \le d$.
  \item \emph{$\mathrm{SA}$-rank $\ge d + 1$ and Lasserre rank $\in [\lfloor \frac{d^2}{4(2d+1)} \rfloor + 1, 2d]$:} Set $y_A := 2^{-|A|}$ (uniform $\{0, 1\}^m$ moments, $m = 2d + 1$, violating $\sum y_{\{r\}} = d + \tfrac{1}{2} > d$). For $\mathrm{SA}_d$: for any $S \subseteq [m]$ and disjoint $|I| + |J| \le d$, $\mathbb{E}[(d + |S| - 2\sum_{r \in S} z_r)\prod_I z_i \prod_J (1 - z_j)] = 2^{-|I|-|J|}(d - |S \cap I| + |S \cap J|) \ge 0$. For $\mathrm{Las}_t$: writing $z_r = (1 + \chi_r)/2$, every defining inequality $g_S = d - \sum_{r \in S}\chi_r$ ($s := |S| \le m$) obeys, for any degree-$\le t$ multilinear $p(\boldsymbol{\chi}) = \sum_{|A| \le t}\hat{p}(A)\chi^A$,
  \[
    \mathbb{E}_{\boldsymbol{\chi}}\!\left[\Bigl(\sum_{r \in S}\chi_r\Bigr)p(\boldsymbol{\chi})^2\right] \;=\; 2\sum_{\substack{|A| \le t - 1 \\ r \in S \setminus A}} \hat{p}(A)\hat{p}(A \cup \{r\}).
  \]
  Applying AM--GM $2|\hat{p}(A)\hat{p}(A \cup \{r\})| \le \gamma_j \hat{p}(A)^2 + \gamma_j^{-1}\hat{p}(A \cup \{r\})^2$ with $j := |A \cap S|$ and $\gamma_j := \sqrt{(j + 1)/(s - j)}$ gives each coefficient $\hat{p}(C)^2$ ($|C| \le t$, $c := |C \cap S|$) weight $\sqrt{(c + 1)(s - c)} + \sqrt{c(s - c + 1)} \le 2\sqrt{ts}$ when $|C| \le t - 1$ (since $c + 1 \le t$), and only the second term $\sqrt{c(s - c + 1)} \le \sqrt{ts}$ when $|C| = t$ (since $C$ never appears as $A$). Hence $\mathbb{E}[g_S p^2] \ge (d - 2\sqrt{t(2d + 1)})\mathbb{E}[p^2] \ge 0$ for $t \le \lfloor \frac{d^2}{4(2d+1)} \rfloor$. Finally, at $t = 2d$, $M_{2d+1}(y) \succeq 0$ enforces a true distribution $\mu$ on $\{0, 1\}^{2d+1}$, and for every $|A| = d + 1 \le 2d$ the diagonal entry $0 \le M_{2d}(g_A \cdot y)_{A, A} = \mathbb{E}_\mu[g_A(\mathbf{z})\prod_{j \in A} z_j] = -\Pr_\mu[\mathbf{z}_A = \mathbf{1}_A]$ kills every vertex of weight $\ge d + 1$, giving $\operatorname{Las-rank}(P_{\mathrm{MP}}) \le 2d$. \qedhere
\end{itemize}
\end{proof}

\subsection{Multi-tier separations across five rank tiers}\label{subsec:multi-tier}

We pair Theorem~\ref{thm:seven-cliffs} with three explicit polytopes that separate the five distinct rank tiers ($\mathrm{CG}$, $\mathrm{Split}$, $\{\mathrm{BCC}, \mathrm{LS}, \mathrm{SA}\}$, $\mathrm{LS}_+$, and $\mathrm{Las}$) across the seven hierarchies (note that an earlier separation between logarithmic $\mathrm{CG}$ rank and linear $\mathrm{LS}$ rank was proved by Buresh-Oppenheim et al.~\cite{BGHMP06}):
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{$q$-Uniform independence polytope ($q \ge 2$, $n \ge 2q - 1$):} $P_{n, q} := \{\mathbf{x} \in [0, 1]^n : \sum_{i \in T} x_i \le q - 1 \;\forall T \in \binom{[n]}{q}\}$, with $(P_{n, q})_I = \{\mathbf{x} \in [0, 1]^n : \sum_{i=1}^n x_i \le q - 1\}$ (generalizing Lov\'asz--Schrijver's clique relaxation $\mathrm{FRAC}(K_n) = P_{n, 2}$~\cite{LS91}).
  \item \textbf{Two-inequality cardinality-disjunction switch ($n \ge 2$):} $Q^{\mathrm{card}}_{n, 1} := \{(x_0, \mathbf{x}) \in [0, 1]^{n+1} : \sum_{i=1}^n x_i \le 1 + 2nx_0,\; \sum_{i=1}^n x_i \le 1 + 2n(1 - x_0)\}$, with $(Q^{\mathrm{card}}_{n, 1})_I = \{(x_0, \mathbf{x}) \in [0, 1]^{n+1} : \sum_{i=1}^n x_i \le 1\}$.
  \item \textbf{Three-regime product polytope ($n \ge 16$):} $\mathcal{K}_n := Q_H(\lceil \sqrt{n} \rceil) \times \mathrm{FRAC}(K_n) \subset [0, 1]^{n + \lceil\sqrt{n}\rceil + 1}$ ($O(n^2)$ facets, non-empty integer hull).
\end{enumerate}

\needspace{6\baselineskip}
\begin{theorem}[Exact three-tier, two-inequality, and simultaneous three-regime separations]\label{thm:multi-tier}
\leavevmode\nopagebreak
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Three-tier separation on $P_{n, q}$ ($q \ge 2$, $n \ge 2q - 1$; recovering $\mathrm{FRAC}(K_n)$ at $q = 2$ and generalizing to exact $\operatorname{LS_+-rank} = q - 1$):}
  \begin{align*}
    \operatorname{Las-rank}(P_{n, q}) \le \operatorname{LS_+-rank}(P_{n, q}) &= q - 1, \\
    \operatorname{CG-rank}(P_{n, q}) \ge \operatorname{split-rank}(P_{n, q}) &\ge \bigl\lceil \log_2(n/q) \bigr\rceil,
    \qquad
    \operatorname{BCC},\; \operatorname{LS},\; \operatorname{SA-rank}(P_{n, q}) \ge n - q,
  \end{align*}
  with $\operatorname{CG-rank}(P_{n, q}) = \Theta_q(\log n)$ and $\operatorname{split-rank}(P_{n, q}) = \Theta_q(\log n)$.
  \item \emph{Two-inequality separation from $\mathrm{CG}$ ($n \ge 2$):}
  \begin{gather*}
    \operatorname{split} = \operatorname{BCC} = \operatorname{LS} = \operatorname{LS_+} = \operatorname{SA} = \operatorname{Las-rank}\bigl(Q^{\mathrm{card}}_{n, 1}\bigr) = 1, \\
    \lceil \log_2 n \rceil \;\le\; \operatorname{CG-rank}\bigl(Q^{\mathrm{card}}_{n, 1}\bigr) \;\le\; \lceil \log_2(n - 1) \rceil + 2.
  \end{gather*}
  \item \emph{Simultaneous strict three-regime separation on $\mathcal{K}_n$ ($n \ge 16$):}
  \begin{multline*}
    \operatorname{Las-rank}(\mathcal{K}_n) = 1
    \;\ll\;
    \lceil n^{1/4} \rceil \le \operatorname{LS_+-rank}(\mathcal{K}_n),\; \operatorname{split-rank}(\mathcal{K}_n) \le \lceil \sqrt{n} \rceil + 1 \\
    \;\ll\;
    \operatorname{BCC},\; \operatorname{LS},\; \operatorname{SA-rank}(\mathcal{K}_n) \ge n - 2.
  \end{multline*}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) \emph{Exact $\operatorname{LS_+-rank}(P_{n, q}) = q - 1$:} First observe the face-projection property: if $\mathbf{z} \in N_+(P)$ has $z_k = 1$ (witnessed by $Z \succeq 0$), then $(\mathbf{e}_0 - \mathbf{e}_k)^\top Z(\mathbf{e}_0 - \mathbf{e}_k) = 1 - z_k = 0$ forces $Z(\mathbf{e}_0 - \mathbf{e}_k) = \mathbf{0}$, so $Z_{k, i} = Z_{0, i} = z_i$ and $(Z(\mathbf{e}_0 - \mathbf{e}_i))_k = 1 - z_i = (Z(\mathbf{e}_0 - \mathbf{e}_i))_0$. Hence every positive-mass normalized column $Z\mathbf{e}_i / z_i$ ($z_i > 0$) and $Z(\mathbf{e}_0 - \mathbf{e}_i)/(1 - z_i)$ ($z_i < 1$) lies in $\{1\} \times (P \cap \{x_k = 1\})$, while any zero column trivially satisfies $\mathbf{0} \in 0 \cdot (\{1\} \times (P \cap \{x_k = 1\}))$, giving $N_+^{(t)}(P) \cap \{x_k = 1\} \subseteq N_+^{(t)}(P \cap \{x_k = 1\})$.

By induction on $q \ge 2$, any $\mathbf{x} \in N_+^{(q - 1)}(P_{n, q})$ witnessed by $Y \succeq 0$ obeys $\sum_{i=1}^n Y_{k, i} \le (q - 1)x_k$ for all $k$ (at $q = 2$, $Y_{k, i} = 0$ for $i \neq k$; for $q \ge 3$, $P_{n, q} \cap \{x_k = 1\} = \{x_k = 1\} \times P_{n-1, q-1}$). Evaluating $\mathbf{v} := (\sum_k x_k, -1, \dots, -1)^\top$ in $Y \succeq 0$ gives $0 \le \mathbf{v}^\top Y \mathbf{v} = -(\sum x_k)^2 + \sum_{k, i} Y_{k, i} \le (q - 1)\sum x_k - (\sum x_k)^2$, forcing $\sum x_k \le q - 1$. Conversely, the local layers $V_t := \{\mathbf{w} \in \{0, \tfrac{1}{2}, 1\}^n : |\{i : w_i = 1\}| \le q - 2 - t\}$ ($0 \le t \le q - 2$) satisfy $V_0 \subseteq P_{n, q}$ and $V_{t+1} \subseteq N_+(\operatorname{conv}(V_t))$, placing $\mathbf{1/2} \in N_+^{(q - 2)}(P_{n, q})$ with $\frac{n}{2} > q - 1$.

\emph{Split-rank lower bound:} Set $\alpha_t := \frac{q - 1}{q} 2^{-t}$ and $Q_t := \operatorname{conv}(\{\mathbf{x} \in \{0, 1\}^n : |\mathbf{x}| \le q - 1\} \cup [0, \alpha_t]^n)$ ($Q_0 \subseteq P_{n, q}$). For any $\mathbf{w} \in [0, \alpha_{t+1}]^n$ and split $(\boldsymbol{\pi}, \pi_0)$ with $\pi_0 < \boldsymbol{\pi}^\top \mathbf{w} < \pi_0 + 1$: if $\pi_0 \ge 1$ or $\pi_0 \le -2$, then $\mathbf{0}$ and $2\mathbf{w} \in Q_t$ average to $\mathbf{w}$ on opposite sides of the split. If $\pi_0 = 0$, put $S_+ := \{i : \pi_i \ge 1\}$, $S_- := \{i : \pi_i \le 0\}$, $\mathbf{w} = \mathbf{w}_+ + \mathbf{w}_-$, and $\theta := \sum_{S_+} w_i > 0$. If $\theta \le \tfrac{1}{2}$, then $\mathbf{p}_+ := \sum_{S_+} \frac{w_i}{\theta}\mathbf{e}_i \in Q_t$ ($\boldsymbol{\pi}^\top \mathbf{p}_+ \ge 1$) and $\mathbf{p}_- := \frac{1}{1 - \theta}\mathbf{w}_- \in [0, \alpha_t]^n$ ($\boldsymbol{\pi}^\top \mathbf{p}_- \le 0$) give $\mathbf{w} = \theta\mathbf{p}_+ + (1 - \theta)\mathbf{p}_-$; if $\theta > \tfrac{1}{2}$, then $2\mathbf{w}_+, 2\mathbf{w}_- \in [0, \alpha_t]^n$ average to $\mathbf{w}$ on opposite sides. The case $\pi_0 = -1$ reduces to $\pi_0 = 0$ via $(-\boldsymbol{\pi}, 0)$. At $t = \lceil \log_2(n/q) \rceil - 1$, $n\alpha_t > q - 1$, giving $\operatorname{CG-rank}(P_{n, q}) \ge \operatorname{split-rank}(P_{n, q}) \ge \lceil \log_2(n/q) \rceil$.

\emph{CG-rank upper bound and exact clique rank at $q = 2$:} Standard subset-averaging doubling ($s \mapsto s + \lfloor (s - 1)/(q - 1) \rfloor$) yields $\operatorname{CG-rank}(P_{n, q}) \le (q - 1)\lceil \log_2((n - 1)/(q - 1)) \rceil = O(q\log(n/q))$ (and $\le \lceil \log_2(n - 1) \rceil$ at $q = 2$). At $q = 2$, the matching lower bound follows from $D(s) := \operatorname{conv}(\{\mathbf{0}, \mathbf{e}_1, \dots, \mathbf{e}_n\} \cup [0, 1/s]^n)$ ($s \ge 2$, $D(2) \subseteq \mathrm{FRAC}(K_n)$): for any $\mathbf{a} \in \Z^n$ with $M := \sum_{a_i > 0} a_i$ and $b := \max(\{0\} \cup \{a_i : a_i > 0\})$, we have $\max_{D(s)} \mathbf{a}^\top \mathbf{x} = \max(b, M/s)$. On $[0, 1/(2s - 1)]^n$, $\max \mathbf{a}^\top \mathbf{x} = M/(2s - 1)$ is at most~$b$ when $0 < M < s$ and at most $j := \lfloor M/s \rfloor$ when $M \ge s$ (as $M \le js + s - 1 \le j(2s - 1)$), so $D(2s - 1) \subseteq \mathrm{CG}(D(s))$. Inductively $[0, 1/(2^t + 1)]^n \subseteq \mathrm{CG}^t(\mathrm{FRAC}(K_n))$, whose all-equal corner violates $\sum x_i \le 1$ whenever $2^t + 1 < n$, giving exact $\operatorname{CG-rank}(\mathrm{FRAC}(K_n)) = \lceil \log_2(n - 1) \rceil$.

\emph{$\mathrm{SA}$-rank $\ge n - q$:} Set $s := q - 1$, $M := t + q$, $y_A := \binom{s}{|A|} / \binom{M}{|A|}$ for $|A| \le s$, and $y_A := 0$ for $|A| > s$. For every $g_T = s - \sum_{T} x_u$ ($|T| = q$) and disjoint $|I| + |J| \le t$, $|I \cup J \cup T| \le M$, so embedding $I \cup J \cup T$ into $[M]$ and drawing $X \sim \mathrm{Unif}(\binom{[M]}{s})$ reproduces $y_A = \Pr[A \subseteq X]$ while obeying $|X \cap T| \le s$ pointwise. At $t = n - q - 1$, $\sum_{i=1}^n y_{\{i\}} = \frac{n(q - 1)}{n - 1} > q - 1$.

(b) \emph{Six hierarchies at rank~$1$:} At $x_0 \in \{0, 1\}$, $Q^{\mathrm{card}}_{n, 1}$ reduces to the integral simplex $\Delta_n = \{\mathbf{x} \in [0, 1]^n : \sum x_i \le 1\}$, so $\mathrm{BCC}, \mathrm{SC}, \mathrm{LS}, \mathrm{LS}_+, \mathrm{SA}, \mathrm{Las}$ all reach $(Q^{\mathrm{card}}_{n, 1})_I$ in~$1$ round.

\emph{CG upper bound:} Round~1 derives $x_0 + x_i + x_j \le 2$ (its maximum on $Q^{\mathrm{card}}_{n, 1}$ is $3 - \frac{1}{2n} < 3$, checked on $x_0 \le 1 - \frac{1}{2n}$ versus $x_0 > 1 - \frac{1}{2n}$ via $x_i + x_j \le 1 + 2n(1 - x_0)$) and $(1 - x_0) + x_i + x_j \le 2$. Round~2 averages them to $x_i + x_j \le 1$, and Chv\'atal's clique doubling finishes in $\lceil \log_2(n - 1) \rceil$ additional rounds.

\emph{CG lower bound:} Put $P_t := \operatorname{conv}(\{0, 1\} \times \Delta_n \cup \{\tfrac{1}{2}\} \times [0, 2^{-t}]^n)$ ($P_0 \subseteq Q^{\mathrm{card}}_{n, 1}$). For any $(a_0, \mathbf{a}) \in \Z^{n+1}$ with $A_+ := \sum_{a_i > 0} a_i$ and $a_{\max} := \max(\{0\} \cup \{a_i : a_i > 0\})$, we have $M := \max_{P_t}(a_0 x_0 + \mathbf{a}^\top \mathbf{x}) = \max(\max(0, a_0) + a_{\max},\; \frac{1}{2}a_0 + 2^{-t} A_+)$. For $(\tfrac{1}{2}, \mathbf{x}) \in \{\tfrac{1}{2}\} \times [0, 2^{-(t+1)}]^n$: if $2^{-t} A_+ \ge 2$, the value drops by $2^{-(t+1)} A_+ \ge 1 > M - \lfloor M \rfloor$; if $0 < 2^{-t} A_+ < 2$, then $2^{-(t+1)} A_+ < 1 \le a_{\max}$, so $\frac{1}{2}a_0 + 2^{-(t+1)} A_+ < \max(0, a_0) + a_{\max} \le \lfloor M \rfloor$; if $A_+ = 0$, $\frac{1}{2}a_0 \le \lfloor M \rfloor$. Thus $P_{t+1} \subseteq P_t^{(1)}$, and at $t = \lceil \log_2 n \rceil - 1$, $(\tfrac{1}{2}, 2^{-t}, \dots, 2^{-t}) \in P_t$ violates $\sum x_i \le 1$.

(c) Since both $(Q_H(m))_I$ ($m := \lceil \sqrt{n} \rceil$) and $(\mathrm{FRAC}(K_n))_I$ are non-empty, every hierarchy obeys $\operatorname{rank}_H(P_1 \times P_2) = \max(\operatorname{rank}_H(P_1), \operatorname{rank}_H(P_2))$ (coordinatewise projection gives $\le$, while tensoring with a fixed integer point in the other factor gives $\ge$). Combining Theorem~\ref{thm:kraw-barrier}(c) ($\operatorname{Las-rank}(Q_H(m)) = 1$, $\lceil n^{1/4} \rceil \le \operatorname{LS_+}, \operatorname{split}(Q_H(m)) \le m + 1$) with Part~(a) at $q = 2$ ($\operatorname{Las} = \operatorname{LS_+} = 1$, $\operatorname{split} \le \operatorname{CG} \le \lceil \log_2(n - 1) \rceil \le \lceil \sqrt{n} \rceil + 1$ for $n \ge 16$, and $\operatorname{SA} \ge n - 2$ on $\mathrm{FRAC}(K_n)$) proves all three regimes simultaneously.
\end{proof}

\begin{table}[t]
\centering
\caption{Seven-hierarchy combinatorial separation atlas across explicit $0$--$1$ polytopes (Laurent's $M_{t+1}$ indexing for $\mathrm{SA}$ and $\mathrm{Las}$~\cite{Lau03}; facet counts exclude box constraints; note $P_{\mathrm{match}}(K_{2k+1})$ lives in ambient dimension $N_{\mathrm{var}} = \binom{2k+1}{2} = \Theta(k^2)$, so $k = \Theta(\sqrt{N_{\mathrm{var}}})$).}
\label{tab:seven-atlas}
\small
\setlength{\tabcolsep}{4pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccccc@{}}
\toprule
Polytope Family & $\mathrm{CG}$ & $\mathrm{Split}$ & $\mathrm{BCC}/\mathrm{LS}$ & $\mathrm{SA}$ & $\mathrm{LS}_+$ & $\mathrm{Las}$ \\
\midrule
$P_H(n)$ ($< 4n$), $Q_H(n)$ ($< 5n$) & $\ge \lceil\sqrt{n}\rceil$ & $\ge \lceil\sqrt{n}\rceil$ & $\ge \lceil\sqrt{n}\rceil$ & $\ge \lceil\sqrt{n}\rceil$ & $\ge \lceil\sqrt{n}\rceil$ & $\mathbf{1}$ \\
$P_{\mathrm{Kraw}}(n, r)$ ($\le 2(n+1)^r$, $n = 2^m - 1$, $m \ge 3$) & $\ge \lceil\kappa_{n,r+1}\rceil$ & $\ge \lceil\kappa_{n,r+1}\rceil$ & $\ge \lceil\kappa_{n,r+1}\rceil$ & $\ge \lceil\kappa_{n,r+1}\rceil$ & $\ge \lceil\kappa_{n,r+1}\rceil$ & $\le \mathbf{r}$ \\
$R_k$ (Bisubmodular int., $n = 2k$) & $= k$ & $= k$ & $\ge k$ & $\ge k$ & $\ge k$ & $[\max(1,\lfloor \frac{4}{5}k\rfloor), k]$ \\
$P_{\mathrm{MP}}(M_d, \mathcal{P}_d)$ ($m = 2d+1$) & $= d + 1$ & $= d + 1$ & $\ge d + 1$ & $\ge d + 1$ & $\ge d + 1$ & $[\lfloor \frac{d^2}{4(2d+1)}\rfloor+1, 2d]$ \\
$P_{n, q}$ ($q$-uniform indep., $q \ge 2$) & $\Theta_q(\log n)$ & $\Theta_q(\log n)$ & $\ge n - q$ & $\ge n - q$ & $= \mathbf{q - 1}$ & $\le \mathbf{q - 1}$ \\
$Q^{\mathrm{card}}_{n, 1}$ ($2$-inequality switch) & $\Theta(\log n)$ & $\mathbf{1}$ & $\mathbf{1}$ & $\mathbf{1}$ & $\mathbf{1}$ & $\mathbf{1}$ \\
$\mathcal{K}_n = Q_H(\lceil\sqrt{n}\rceil)\times\mathrm{FRAC}(K_n)$ & $\ge \lceil n^{1/4}\rceil$ & $[\lceil n^{1/4}\rceil, \lceil\sqrt{n}\rceil+1]$ & $\ge n - 2$ & $\ge n - 2$ & $[\lceil n^{1/4}\rceil, \lceil\sqrt{n}\rceil+1]$ & $\mathbf{1}$ \\
$P_{\mathrm{match}}(K_{2k+1})$~\cite{Edm65,ST99,Lau03,MS09,AT11} & $\mathbf{1}$ & $\mathbf{1}$ & $\ge k$ & $\ge k$ & $= k$ & $\Theta(k)$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\footnotesize]
  \def\cw{2.86}
  \def\ch{0.88}

  \foreach \j/\hname in {0/{$\mathrm{CG}$}, 1/{$\mathrm{Split}\ (\mathrm{SC})$}, 2/{$\mathrm{BCC}/\mathrm{LS}$}, 3/{$\mathrm{SA}$}, 4/{$\mathrm{LS}_+$}, 5/{$\mathrm{Lasserre}$}}{
    \node[font=\small\bfseries] at (3.6 + \j*\cw + 0.5*\cw, 5.66) {\hname};
  }
  \node[font=\small\bfseries, anchor=east] at (3.4, 5.66) {Polytope Family};

  \newcommand{\hcell}[6]{
    \draw[fill=#3, draw=#4, #6, rounded corners=1.8pt] (3.6 + #2*\cw + 0.06, #1*\ch + 0.07) rectangle (3.6 + #2*\cw + \cw - 0.06, #1*\ch + \ch - 0.07);
    \node[font=\footnotesize\bfseries, text=#4!80!black] at (3.6 + #2*\cw + 0.5*\cw, #1*\ch + 0.5*\ch) {#5};
  }
  \newcommand{\hcelllin}[3]{
    \draw[fill=failredfill, draw=failred, very thick, rounded corners=1.8pt] (3.6 + #2*\cw + 0.06, #1*\ch + 0.07) rectangle (3.6 + #2*\cw + \cw - 0.06, #1*\ch + \ch - 0.07);
    \path[pattern=north east lines, pattern color=failred!75!black] (3.6 + #2*\cw + 0.06, #1*\ch + 0.07) rectangle (3.6 + #2*\cw + \cw - 0.06, #1*\ch + \ch - 0.07);
    \node[font=\footnotesize\bfseries, text=failred!85!black, fill=failredfill!65!white, inner sep=1.4pt, rounded corners=1pt] at (3.6 + #2*\cw + 0.5*\cw, #1*\ch + 0.5*\ch) {#3};
  }

  \node[anchor=east, font=\small] at (3.45, 5*\ch + 0.5*\ch) {$P_H(n)$ ($< 4n$ facets)};
  \hcell{5}{0}{accentpurplefill}{accentpurple}{$\ge\lceil\sqrt{n}\rceil$}{thick, densely dotted}
  \hcell{5}{1}{accentpurplefill}{accentpurple}{$\ge\lceil\sqrt{n}\rceil$}{thick, densely dotted}
  \hcell{5}{2}{accentpurplefill}{accentpurple}{$\ge\lceil\sqrt{n}\rceil$}{thick, densely dotted}
  \hcell{5}{3}{accentpurplefill}{accentpurple}{$\ge\lceil\sqrt{n}\rceil$}{thick, densely dotted}
  \hcell{5}{4}{accentpurplefill}{accentpurple}{$\ge\lceil\sqrt{n}\rceil$}{thick, densely dotted}
  \hcell{5}{5}{okgreenfill}{okgreen}{$1$}{thick}

  \node[anchor=east, font=\small] at (3.45, 4*\ch + 0.5*\ch) {$R_k,\, P_{\mathrm{MP}}$ (Linear)};
  \hcelllin{4}{0}{$\Omega(n)$}
  \hcelllin{4}{1}{$\Omega(n)$}
  \hcelllin{4}{2}{$\Omega(n)$}
  \hcelllin{4}{3}{$\Omega(n)$}
  \hcelllin{4}{4}{$\Omega(n)$}
  \hcelllin{4}{5}{$\Omega(n)$}

  \node[anchor=east, font=\small] at (3.45, 3*\ch + 0.5*\ch) {$P_{n, q}$ ($q \ge 2$ fixed)};
  \hcell{3}{0}{logbluefill}{accentblue}{$\Theta_q(\log n)$}{thick, dash dot}
  \hcell{3}{1}{logbluefill}{accentblue}{$\Theta_q(\log n)$}{thick, dash dot}
  \hcelllin{3}{2}{$\ge n - q$}
  \hcelllin{3}{3}{$\ge n - q$}
  \hcell{3}{4}{okgreenfill}{okgreen}{$q - 1$}{thick}
  \hcell{3}{5}{okgreenfill}{okgreen}{$\le q - 1$}{thick}

  \node[anchor=east, font=\small] at (3.45, 2*\ch + 0.5*\ch) {$Q^{\mathrm{card}}_{n,1}$ ($2$-ineq.\ switch)};
  \hcell{2}{0}{logbluefill}{accentblue}{$\Theta(\log n)$}{thick, dash dot}
  \hcell{2}{1}{okgreenfill}{okgreen}{$1$}{thick}
  \hcell{2}{2}{okgreenfill}{okgreen}{$1$}{thick}
  \hcell{2}{3}{okgreenfill}{okgreen}{$1$}{thick}
  \hcell{2}{4}{okgreenfill}{okgreen}{$1$}{thick}
  \hcell{2}{5}{okgreenfill}{okgreen}{$1$}{thick}

  \node[anchor=east, font=\small] at (3.45, 1*\ch + 0.5*\ch) {$\mathcal{K}_n$ ($3$-regime)};
  \hcell{1}{0}{accentpurplefill}{accentpurple}{$\ge\lceil n^{1/4}\rceil$}{thick, densely dotted}
  \hcell{1}{1}{accenttealfill}{accentteal}{\scriptsize$[\lceil n^{1/4}\rceil,\lceil\sqrt{n}\rceil{+}1]$}{thick, densely dashed}
  \hcelllin{1}{2}{$\ge n - 2$}
  \hcelllin{1}{3}{$\ge n - 2$}
  \hcell{1}{4}{accenttealfill}{accentteal}{\scriptsize$[\lceil n^{1/4}\rceil,\lceil\sqrt{n}\rceil{+}1]$}{thick, densely dashed}
  \hcell{1}{5}{okgreenfill}{okgreen}{$1$}{thick}

  \node[anchor=east, font=\small] at (3.45, 0*\ch + 0.5*\ch) {$P_{\mathrm{match}}(K_{2k+1})$ (prior, $\dim\Theta(k^2)$)};
  \hcell{0}{0}{okgreenfill}{okgreen}{$1$}{thick}
  \hcell{0}{1}{okgreenfill}{okgreen}{$1$}{thick}
  \hcell{0}{2}{accentpurplefill}{accentpurple}{$\ge k$}{thick, densely dotted}
  \hcell{0}{3}{accentpurplefill}{accentpurple}{$\ge k$}{thick, densely dotted}
  \hcell{0}{4}{accenttealfill}{accentteal}{$k$}{thick, densely dashed}
  \hcell{0}{5}{accenttealfill}{accentteal}{$\Theta(k)$}{thick, densely dashed}

  \draw[fill=okgreenfill, draw=okgreen, thick, rounded corners=1.2pt] (3.10, -0.64) rectangle (3.58, -0.30);
  \node[anchor=west, font=\footnotesize] at (3.72, -0.47) {Constant $O(1)$};
  \draw[fill=logbluefill, draw=accentblue, thick, dash dot, rounded corners=1.2pt] (7.55, -0.64) rectangle (8.03, -0.30);
  \node[anchor=west, font=\footnotesize] at (8.17, -0.47) {Logarithmic $\Theta(\log n)$};
  \draw[fill=failredfill, draw=failred, very thick, rounded corners=1.2pt] (12.85, -0.64) rectangle (13.33, -0.30);
  \path[pattern=north east lines, pattern color=failred!75!black] (12.85, -0.64) rectangle (13.33, -0.30);
  \node[anchor=west, font=\footnotesize] at (13.47, -0.47) {Dimension-linear $\Omega(n)$};

  \draw[fill=accenttealfill, draw=accentteal, thick, densely dashed, rounded corners=1.2pt] (3.10, -1.16) rectangle (3.58, -0.82);
  \node[anchor=west, font=\footnotesize] at (3.72, -0.99) {Two-sided sublinear in ambient dim.};
  \draw[fill=accentpurplefill, draw=accentpurple, thick, densely dotted, rounded corners=1.2pt] (10.15, -1.16) rectangle (10.63, -0.82);
  \node[anchor=west, font=\footnotesize] at (10.77, -0.99) {Pure lower bound ($\ge n^{1/4}$, $\ge\sqrt{n}$, or $\ge k$)};
\end{tikzpicture}%
}
\caption{Rank-regime map of the seven-hierarchy combinatorial separation atlas (Theorems~\ref{thm:kraw-barrier}, \ref{thm:seven-cliffs}, and~\ref{thm:multi-tier}), alongside odd-clique matching $P_{\mathrm{match}}(K_{2k+1})$~\cite{Edm65,ST99,Lau03,MS09,AT11} (ambient dimension $\binom{2k+1}{2} = \Theta(k^2)$, so $k$ is sublinear). All seven hierarchies hit dimension-linear rank on $R_k$ and $P_{\mathrm{MP}}$, while the remaining rows witness strict separations across all five rank tiers.}
\label{fig:seven-atlas}
\end{figure}

\section{Discussion and Open Problems}\label{sec:discussion}

Sections~\ref{sec:krawtchouk} and~\ref{sec:seven-atlas} determine the exact spectral limit of Lasserre's hierarchy on $W_0(c)$-protected $0$--$1$ polytopes and organize the seven classical hierarchies into a five-tier combinatorial atlas. These bounds point naturally to sharper questions beyond symmetric half-integral protection and on the exact Lasserre constants:

\paragraph{Open Problem 4.1 (Breaking $\Theta(\sqrt{rn})$ beyond $W_0(c)$).}
Theorem~\ref{thm:kraw-barrier}(a) shows that within the class of $W_0(c)$-protected $0$--$1$ polytopes, Lasserre level~$1$ can never surpass $c^*(n, 1) = \lceil\sqrt{n}\rceil - 1$, and the $< 4n$-facet Sylvester--Hadamard polytope $P_H(n)$ attains this ceiling. Whether a polynomial-facet $0$--$1$ polytope with genuinely correlated (non-$W_0(c)$) protection can achieve $\operatorname{Las-rank} = O(1)$ alongside $\operatorname{LS_+-rank} = \omega(\sqrt{n})$---for instance $\Omega(n^{2/3})$ or $\Omega(n)$---remains open.

\needspace{7\baselineskip}
\paragraph{Conjecture 4.2 (Exact Lasserre rank on $R_k$ and $P_{\mathrm{MP}}$).}
Theorem~\ref{thm:seven-cliffs} determines $\operatorname{CG-rank}$ and $\operatorname{split-rank}$ exactly on two-way bisubmodular intersection $R_k$ and linear matroid parity $P_{\mathrm{MP}}(M_d, \mathcal{P}_d)$, while bracketing Lasserre rank in $[\max(1, \lfloor \frac{4}{5}k\rfloor), k]$ on $R_k$ and $[\lfloor \frac{d^2}{4(2d+1)}\rfloor + 1, 2d]$ on $P_{\mathrm{MP}}(M_d, \mathcal{P}_d)$. We conjecture that $\operatorname{Las-rank}(R_k) = k$ for every $k \ge 1$ (matching $\operatorname{SA-rank}(R_k) = k$), while pinning down the exact constant on $P_{\mathrm{MP}}(M_d, \mathcal{P}_d)$ remains open.

\medskip\noindent
Extensions to asymmetric biased-$W_p(c)$ barriers, multi-split and convex-cover/Stabbing Planes bounds, quantum $\mathrm{NPA}_r$ thresholds, and compact-manifold sum-of-squares rates are developed in the companion expanded edition~\cite{Goel2026Expanded}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.


{\small
\begin{thebibliography}{99}
\setlength{\itemsep}{0pt}
\setlength{\parskip}{0pt}

\bibitem{AT11}
Y.~H.~Au and L.~Tun\c{c}el,
\emph{Complexity analyses of Bienstock--Zuckerberg and Lasserre relaxations on the matching and stable set polytopes},
Proc.\ 15th Conf.\ Integer Program.\ Combin.\ Optim.\ (IPCO 2011), LNCS \textbf{6655}, pp.~14--26.

\bibitem{AT18}
Y.~H.~Au and L.~Tun\c{c}el,
\emph{Elementary polytopes with high lift-and-project ranks for strong positive semidefinite operators},
\emph{Discrete Optim.} \textbf{27} (2018), 103--129.

\bibitem{AT25}
Y.~H.~Au and L.~Tun\c{c}el,
\emph{Stable set polytopes with high lift-and-project ranks for the Lov\'asz--Schrijver SDP operator},
\emph{Math.\ Program.} \textbf{212}(1--2) (2025), 79--114.

\bibitem{AS24}
A.~Avni and A.~Samorodnitsky,
\emph{Eigenvalues and eigenfunctions of a Hamming ball},
preprint, arXiv:2411.14597, November 2024.

\bibitem{Bal79}
E.~Balas,
\emph{Disjunctive programming},
\emph{Ann.\ Discrete Math.} \textbf{5} (1979), 3--51.

\bibitem{BCC93}
E.~Balas, S.~Ceria, and G.~Cornu\'ejols,
\emph{A lift-and-project cutting plane algorithm for mixed $0$--$1$ programs},
\emph{Math.\ Program.} \textbf{58} (1993), 295--324.

\bibitem{Bou87}
A.~Bouchet,
\emph{Greedy algorithm and symmetric matroids},
\emph{Math.\ Program.} \textbf{38} (1987), 147--159.

\bibitem{BGHMP06}
J.~Buresh-Oppenheim, N.~Galesi, S.~Hoory, A.~Magen, and T.~Pitassi,
\emph{Rank bounds and integrality gaps for cutting planes procedures},
\emph{Theory of Computing} \textbf{2} (2006), 65--90.

\bibitem{Chv73}
V.~Chv\'atal,
\emph{Edmonds polytopes and a hierarchy of combinatorial problems},
\emph{Discrete Math.} \textbf{4} (1973), 305--337.

\bibitem{CD01}
W.~Cook and S.~Dash,
\emph{On the matrix-cut rank of polyhedra},
\emph{Math.\ Oper.\ Res.} \textbf{26}(1) (2001), 19--30.

\bibitem{CKS90}
W.~Cook, R.~Kannan, and A.~Schrijver,
\emph{Chv\'atal closures for mixed integer programming problems},
\emph{Math.\ Program.} \textbf{47} (1990), 155--174.

\bibitem{CL01}
G.~Cornu\'ejols and Y.~Li,
\emph{Elementary closures for integer programs},
\emph{Oper.\ Res.\ Lett.} \textbf{28}(1) (2001), 1--8.

\bibitem{CL02}
G.~Cornu\'ejols and Y.~Li,
\emph{On the rank of mixed $0,1$ polyhedra},
\emph{Math.\ Program.} \textbf{91} (2002), 391--397.

\bibitem{CPW26}
G.~Cornu\'ejols, V.~Patil, and J.~Wei,
\emph{The Lasserre rank of the cropped hypercube},
preprint, arXiv:2609.27748, September 2026.

\bibitem{DD21}
S.~Dash and Y.~Dubey,
\emph{On polytopes with linear rank with respect to generalizations of the split closure},
preprint, arXiv:2110.04344, October 2021.

\bibitem{DelPia26}
A.~Del Pia,
\emph{A quadratic upper bound on the Chv\'atal rank of polytopes in the $0/1$-cube},
preprint, arXiv:2609.32210, September 2026.

\bibitem{Edm65}
J.~Edmonds,
\emph{Maximum matching and a polyhedron with $0,1$-vertices},
\emph{J.\ Res.\ Nat.\ Bur.\ Standards B} \textbf{69} (1965), 125--130.

\bibitem{ES03}
F.~Eisenbrand and A.~S.~Schulz,
\emph{Bounds on the Chv\'atal rank of polytopes in the $0/1$-cube},
\emph{Combinatorica} \textbf{23}(2) (2003), 245--261.

\bibitem{Goel2026Expanded}
D.~Goel,
\emph{Expanded Version of ``Exact Lasserre Barriers and Seven-Hierarchy Separations for Binary Polytopes''},
preprint, December 2026, Hexagon: \url{https://hexagonmath.org/2612.00145} and Zenodo: \url{https://doi.org/10.5281/zenodo.24717367} and Palomar: \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-03-000086&version=1}

\bibitem{Gri01}
D.~Grigoriev,
\emph{Linear lower bound on degrees of Positivstellensatz calculus proofs for the parity},
\emph{Theoret.\ Comput.\ Sci.} \textbf{259}(1--2) (2001), 613--622.

\bibitem{Jer75}
R.~G.~Jeroslow,
\emph{On defining sets of vertices of the hypercube by linear inequalities},
\emph{Discrete Math.} \textbf{11}(2) (1975), 119--124.

\bibitem{Kur19}
A.~Kurpisz,
\emph{Sum-of-squares bounds via boolean function analysis},
Proc.\ 46th Int.\ Colloq.\ Automata, Languages, and Programming (ICALP 2019), LIPIcs \textbf{132}, pp.~79:1--79:15.

\bibitem{KLM17}
A.~Kurpisz, S.~Lepp\"anen, and M.~Mastrolilli,
\emph{On the hardest problem formulations for the $0/1$ Lasserre hierarchy},
\emph{Math.\ Oper.\ Res.} \textbf{42}(1) (2017), 135--143 (arXiv:1510.01891).

\bibitem{KLM20}
A.~Kurpisz, S.~Lepp\"anen, and M.~Mastrolilli,
\emph{Sum-of-squares hierarchy lower bounds for symmetric formulations},
\emph{Math.\ Program.} \textbf{182}(1--2) (2020), 369--397 (arXiv:1407.1746).

\bibitem{Las01}
J.~B.~Lasserre,
\emph{Global optimization with polynomials and the problem of moments},
\emph{SIAM J.\ Optim.} \textbf{11}(3) (2001), 796--817.

\bibitem{Lau03}
M.~Laurent,
\emph{A comparison of the Sherali--Adams, Lov\'asz--Schrijver, and Lasserre relaxations for $0$--$1$ programming},
\emph{Math.\ Oper.\ Res.} \textbf{28}(3) (2003), 470--496.

\bibitem{Lov80}
L.~Lov\'asz,
\emph{Matroid matching and some applications},
\emph{J.\ Combin.\ Theory Ser.\ B} \textbf{28}(2) (1980), 208--236.

\bibitem{LS91}
L.~Lov\'asz and A.~Schrijver,
\emph{Cones of matrices and set-functions and $0$--$1$ optimization},
\emph{SIAM J.\ Optim.} \textbf{1}(2) (1991), 166--190.

\bibitem{MS77}
F.~J.~MacWilliams and N.~J.~A.~Sloane,
\emph{The Theory of Error-Correcting Codes},
North-Holland, Amsterdam, 1977.

\bibitem{MS09}
C.~Mathieu and A.~Sinclair,
\emph{Sherali--Adams relaxations of the matching polytope},
Proc.\ 41st ACM Symp.\ Theory Comput.\ (STOC 2009), pp.~293--302.

\bibitem{RS17}
T.~Rothvo\ss{} and L.~Sanit\`a,
\emph{$0/1$ polytopes with quadratic Chv\'atal rank},
\emph{Oper.\ Res.} \textbf{65}(1) (2017), 212--220 (arXiv:1204.4753).

\bibitem{Sch08}
G.~Schoenebeck,
\emph{Linear level Lasserre lower bounds for certain $k$-CSPs},
Proc.\ 49th IEEE Symp.\ Found.\ Comput.\ Sci.\ (FOCS 2008), pp.~593--602.

\bibitem{SA90}
H.~D.~Sherali and W.~P.~Adams,
\emph{A hierarchy of relaxations between the continuous and convex hull representations for zero-one programming problems},
\emph{SIAM J.\ Discrete Math.} \textbf{3}(3) (1990), 411--430.

\bibitem{SL23}
L.~Slot and M.~Laurent,
\emph{Sum-of-squares hierarchies for binary polynomial optimization},
\emph{Math.\ Program.} \textbf{197}(2) (2023), 621--660 (arXiv:2011.04027).

\bibitem{ST99}
T.~Stephen and L.~Tun\c{c}el,
\emph{On a representation of the matching polytope via semidefinite liftings},
\emph{Math.\ Oper.\ Res.} \textbf{24}(1) (1999), 1--7.

\end{thebibliography}
}
\end{document}